\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=15pt,headsep=15pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,xcolor}
\definecolor{navy}{HTML}{17334A}
\definecolor{teal}{HTML}{075D60}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Jonathan Hollin},pdftitle={Correcting one wrong answer in pairwise scores on permutations},
 bookmarksnumbered=true]{hyperref}
\renewcommand{\arraystretch}{1.14}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}

\newcommand{\tr}{\mathsf T}

\newcommand{\Z}{\mathbb Z}
\newcommand{\lead}[1]{\par\medskip\noindent{\color{teal}\bfseries #1}\enspace\ignorespaces}
\newcommand{\parthead}[3]{\clearpage\markright{#1}\section{#2}\label{#3}}
\makeatletter
\def\ps@reader{\def\@oddhead{\sffamily\small\color{teal}%
  One-error recovery\hfil\rightmark\hfil\thepage}%
  \let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot
  \let\@mkboth\markboth\def\sectionmark##1{}\def\subsectionmark##1{}}
\makeatother
\begin{document}
\thispagestyle{plain}\markright{The question}
\begin{center}
{\LARGE\bfseries\color{navy} Correcting one wrong answer in\\[3pt]
pairwise scores on permutations\par}
\medskip
Jonathan Hollin \quad $\cdot$ \quad 29 December 2026 \quad $\cdot$ \quad
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\\[2pt]
{\small\itshape Primarily AI-generated. See page~\pageref{disclosure} for the contributor's role.}
\end{center}
\noindent Someone has a rule for scoring the 120 ways to arrange five numbered
cards. You can ask for the score of any arrangement. You see only the total,
and one answer may be wrong by any amount. Can you still work out the
score of \emph{every} arrangement?

\lead{The answer depends on the rule.} If each arrangement had its own
unrelated score, even 119 perfect answers would tell you nothing about
the last one. For the pairwise rules below, 78 well-chosen arrangements
suffice with perfect answers. With one possible error the exact minimum
is 80. We prove that the cost of allowing one error is exactly two extra
queries for every $n\ge5$, with all queries chosen in advance.

\section{What does a query measure?}\label{question}
Write a permutation $\pi\in S_n$ as a list of the numbers $1,\ldots,n$,
each used once. In $\pi=(3,5,1,2,4)$, position 1 holds 3 and position 2
holds 5. A rule might award two points for starting with $3,5$, deduct
one for starting with $5,3$, and give zero otherwise. Our list earns 2.

\pdfbookmark[2]{Which scores are allowed?}{allowed}\subsection*{Which scores are allowed?}
Use a separate table for each pair of positions $i<j$. Look up the
two cards there, in order, and add the number from that table to the
running total. On five cards you make ten lookups. The tables hold
arbitrary rational numbers and stay fixed from one query to the next.
You know the arrangement you asked about, but neither the tables nor
the individual contributions.

Write $c_{i,j,a,b}$ for the entry at $(a,b)$ in table $(i,j)$. The test
for using that entry is
\[
 g_{i,j,a,b}(\pi)=
 \begin{cases}
 1 &\text{if }\pi(i)=a\text{ and }\pi(j)=b,\\
 0 &\text{otherwise.}
 \end{cases}
\]
Exactly one test per table gives 1. The allowed functions form the
rational span $V_n$ of the tests. A query returns the single number
\[
 \boxed{\displaystyle f(\pi)=\sum_{i<j}c_{i,j,\pi(i),\pi(j)}
   =\sum_{i<j}\ \sum_{a\ne b}c_{i,j,a,b}\,g_{i,j,a,b}(\pi).}
\]
Our example is $2g_{1,2,3,5}-g_{1,2,5,3}$. Only two entries in one table
are nonzero. In general all ten tables can contribute on five cards.

\lead{What can we recover?} We seek all totals. The tables themselves
can be ambiguous. Add 1 throughout table $(1,2)$ and subtract 1 throughout
table $(1,3)$. Every total stays the same. Page~\pageref{doty} explains
why the tests are called quadratic in permutation matrix entries.

\clearpage\markright{The theorem and the lower bound}
\subsection{How many answers determine the function?}\label{answer}
List the values of the basic tests in a fixed order as a row $v(\pi)$.
A query applies this row to the column $c$ of weights. Stack the rows
for all $n!$ permutations in a matrix. Its columns span $V_n$, so its
row rank is the dimension $d=d_n$ of the space of score functions.
The calculation on page~\pageref{rankproof} gives
\[
 d_n=1+(n-1)^2+
 \left(\frac{n(n-3)}2\right)^2+
 \left(\frac{(n-1)(n-2)}2\right)^2.
\]
Choose $d$ independent rows. Every other row is their linear combination.
Apply that same combination to the $d$ correct replies to obtain the
score at any other permutation. Fewer than $d$ queries leave some nonzero
function in $V_n$ indistinguishable from zero.

\lead{One error.} A \emph{panel} is a list of permutations chosen before
any replies arrive. A correct reply is the rational number $f(\pi)$.
At most one of these numbers may be replaced by a different rational
number. Call a panel of $d+2$ permutations \emph{successful} if deleting
any two rows leaves $d$ independent rows.

\begin{theorem}\label{main}
For every integer $n\ge5$ there exists a successful panel of distinct
permutations in $S_n$. It permits correction of one arbitrary error and
recovery of the entire score function. No shorter fixed list works for
all $f\in V_n$, even if repetitions are allowed.
\end{theorem}

\lead{Why one spare answer fails.} In a list of $d+1$ queries set aside
two positions. Some nonzero $h\in V_n$ vanishes on the other $d-1$.
Suppose its two remaining values are $a,b$. All replies outside these
two positions are zero. Consider the following possibilities.
\begin{center}
\begin{tabular}{lcc}
\toprule
& First position & Second position\\ \midrule
True answers for the zero function & 0 & 0\\
Received answers & $a$ & 0\\
True answers for $h$ & $a$ & $b$\\ \bottomrule
\end{tabular}
\end{center}
Both functions explain the received list with at most one error. A shorter
working list could be padded to length $d+1$, so it too is impossible.

\lead{Why two spare answers suffice on a successful panel.}
Two candidate functions consistent with the replies each disagree with
at most one reply. They therefore agree with each other in at least $d$
places. Those rows are a basis, forcing the functions to coincide.
Conversely, if some $d$ rows were dependent, the same ambiguity as in
the table would arise on the other two. The existence of a successful
panel is the part that requires the construction below.

\clearpage\markright{Four replies by hand}
\pdfbookmark[2]{Four replies by hand}{four}
\subsection*{How can two checks tell us which reply changed?}
Before tackling all 80 replies, try a smaller family of rules on the
same five cards. Suppose a score depends on the first card $k$ by
the rule $A+Bk$, with $A,B$ unknown. This fits page 1. Put $A+Ba$
in every entry $(a,b)$ of table $(1,2)$ and zero in all other tables.

Two correct answers at different first cards determine the line.
Ask instead for four totals, with first cards $1,2,3,4$ in that order.
Suppose you receive
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Arrangement & $12345$ & $23451$ & $34512$ & $45123$\\
First card & 1 & 2 & 3 & 4\\
Reported total & 5 & 7 & 13 & 11\\
\bottomrule
\end{tabular}
\end{center}
\lead{Compute two discrepancies.} Correct totals form an arithmetic
progression. Subtract consecutive increments to get two quantities
that should both vanish. For these replies they give
\[
 \begin{aligned}
 s_1&=y_1-2y_2+y_3=5-14+13=4,\\
 s_2&=y_2-2y_3+y_4=7-26+11=-8.
 \end{aligned}
\]
\lead{Read off the location.} If one reply is too large by $e$ (negative
if too small), it changes the two checks by $e$ times its coefficients.
Read each column vertically.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
& Reply 1 & Reply 2 & Reply 3 & Reply 4\\ \midrule
Coefficient in $s_1$ & 1 & $-2$ & 1 & 0\\
Coefficient in $s_2$ & 0 & 1 & $-2$ & 1\\
\bottomrule
\end{tabular}
\end{center}
The observed pair $(4,-8)$ equals $4(1,-2)$. Only the third column
has the right ratio, even allowing a change of sign. Subtract 4 from
13. The corrected totals $5,7,9,11$ give $A=3$, $B=2$. An unqueried
arrangement starting with 5 therefore scores 13.

\lead{What survives for the full problem?}
With arbitrary pair tables the four totals need not form a progression.
Indeed the first table alone could assign them four unrelated values.
What survives is the idea of two sums that vanish for every allowed
rule, with a different direction for each possible error. The next
page derives the sums from the arrangements. The hard part of the
theorem is finding actual arrangements that give distinct directions
at every size.

\clearpage\markright{Locating the error}
\subsection{How do two checks locate a single error?}\label{decode}
On a successful panel, take the first $d$ rows as a basis and stack them in a matrix $B$. Write
the last two rows as $\alpha^{\tr}B$ and $\beta^{\tr}B$, where $\alpha$
and $\beta$ are columns of length $d$. For the received numbers $y_i$,
subtract the predicted total from each extra answer. This gives the pair
\[
 s=\left(y_{d+1}-\sum_{i=1}^d\alpha_i y_i,\quad
          y_{d+2}-\sum_{i=1}^d\beta_i y_i\right).
\]
With exact answers the pair $s$ is zero. If just one reply changes by
$e$, then $s=e\,r_i$, where $r_i$ lists the two coefficients of
reply $i$. We call $r_i$ its \emph{label}. We now write each pair as a row.
\[
 R=\begin{pmatrix}-\alpha&-\beta\\1&0\\0&1\end{pmatrix},
 \qquad
 r_i=\begin{cases}
 (-\alpha_i,-\beta_i)&1\le i\le d,\\
 (1,0)&i=d+1,\\
 (0,1)&i=d+2 .
 \end{cases}
\]
The columns of $R$ give two independent relations on the panel rows.
There are exactly two independent relations because the rank is $d$
and the panel has $d+2$ rows. Any other basis of relations multiplies
all labels on the right by the same invertible matrix.

\lead{The criterion used throughout the proof.}
Deleting rows $i,j$ leaves a dependence precisely when some nonzero
relation on the full panel vanishes at both positions. Every relation is
$Rx$ for a two-component column $x$. The conditions $r_ix=r_jx=0$
admit a nonzero $x$ exactly when the two labels have zero determinant.
Consequently
\[
 \boxed{\text{The panel succeeds}\quad\Longleftrightarrow\quad
 \det\!\begin{pmatrix}r_i\\r_j\end{pmatrix}\ne0
 \quad\text{for every }i\ne j.}
\]
Equivalently, every label is nonzero and no two lie on the same line
through the origin. We call this property \emph{separation}. A line here
includes both signs of a vector, since an error can have either sign.

\lead{Decoding.} If $s=0$, all answers are correct under our promise.
Otherwise the direction of $s$ selects exactly one label. Divide either
nonzero component of $s$ by the corresponding component of that label.
The quotient is the signed error $e$. Subtract $e$ from that reply, then
interpolate from the corrected basis as on page~\pageref{answer}.
For instance, $s=(0,-7)$ means that the last reply is seven too small.
The next page corrects a basis reply. Both checks then change.

\clearpage\markright{An error on five letters}
\subsection{A complete calculation with five letters}\label{worked}
For $n=5$, we have $d=1+16+25+36=78$. The panel contains 80 of the
120 possible permutations. To check the arithmetic, take the scoring
rule from page 1, $f=2g_{1,2,3,5}-g_{1,2,5,3}$. Imagine that the person
answering knows this rule and that the person doing the decoding knows
only the panel, its labels and the received totals.

Here are \emph{all} the rows for which this particular rule gives a
nonzero answer. We write $35214$ for $(3,5,2,1,4)$. We multiply both
checks by 547 throughout this example to give integer weights.
\begin{center}
\begin{tabular}{rcrrrr}
\toprule
Reply & Permutation & True total & Received & Weight 1 & Weight 2\\ \midrule
10 & 53142 & $-1$ & $-1$ & 173 & 378\\
11 & 35214 & 2 & $13/3$ & 371 & 17\\
36 & 35142 & 2 & 2 & $-489$ & $-161$\\
57 & 53124 & $-1$ & $-1$ & 707 & $-463$\\
58 & 53241 & $-1$ & $-1$ & $-556$ & 91\\
62 & 53412 & $-1$ & $-1$ & $-324$ & $-6$\\
64 & 35421 & 2 & 2 & $-736$ & 270\\
68 & 35241 & 2 & 2 & 854 & $-126$\\
\bottomrule
\end{tabular}
\end{center}
The other 72 replies are zero. The decoder never sees the true-total
column. It is here so the reader can verify the correction independently.

\lead{Check the totals.} The four weight pairs for words beginning
with $35$ sum to $(0,0)$. For instance, $371-489-736+854=0$.
The four pairs for $53$ also sum to zero. Multiplying each received
number by its two weights and adding gives
\[
 547s=(2597/3,119/3)=\tfrac73(371,17).
\]
Among all 80 labels only reply 11 has this direction. Its excess is
$(119/3)/17=7/3$. The corrected answer is $13/3-7/3=2$.

\lead{Recover an answer we never requested.} Our opening list $35124$
is absent from the panel. Express its test row in the first 78 rows
by elimination. For the eight replies in the table, in order, the
coefficients have numerators
\[
 -103,\quad402,\quad54,\quad281,\quad-197,\quad19,\quad-308,\quad399
\]
over the common denominator 547. The other 70 basis replies are zero.
Using just the corrected totals gives
\[
 f(35124)=\frac{2(402+54-308+399)-(-103+281-197+19)}{547}=2.
\]
This agrees with the rule on page 1. The calculation used no knowledge
of the weights defining that rule.
\lead{What was checked beyond the table?}
The five-letter certificate gives rank 78 and all $\binom{80}{2}=3160$
label determinants nonzero. One can reconstruct it from the list and
the procedure in Appendix~\ref{fiveexample}. The formal data use
letters 0 through 4, so reply 11 there is $24103$. Reply numbers in
this table start at 1. Relabeling the letters does not change a single
row relation.

\clearpage\markright{Permutation matrices and bases}
\subsection{Why call these scores quadratic?}\label{doty}
Write $P_\pi e_i=e_{\pi(i)}$ for the permutation matrix. Entry $(a,i)$
equals 1 exactly when position $i$ contains $a$. The test for $i\mapsto a$ and
$j\mapsto b$ is their product.
\[
 g_{i,j,a,b}(\pi)=(P_\pi)_{ai}(P_\pi)_{bj}
       =(P_\pi\otimes P_\pi)_{(a,b),(i,j)}.
\]
This is the sense in which a pairwise score is \emph{quadratic} in
matrix entries. The values in the list are labels. We do not square them.

Conversely, interchanging both inputs and both outputs preserves the
product. Distinct inputs with equal outputs give zero. On a repeated
input the only nonzero possibility is a single assignment, and for
$j\ne i$ we have
\[
 (P_\pi)_{ai}=\sum_{b\ne a}(P_\pi)_{ai}(P_\pi)_{bj}.
\]
Thus the tensor squares and the evaluation rows have exactly the same
linear relations. Doty's Theorem~1 \cite{doty} with $r=2$ gives a basis
indexed by the permutations containing an increasing subsequence of
length $n-2$. Write $D_n$ for this set. The subsequence may skip positions.

\subsection{Can we keep this basis and append two rows?}
Consider all lists beginning with a prescribed pair $a,b$ of distinct
values in $\{3,\ldots,n\}$, except the pair $(3,4)$. Exactly one such
list lies in $D_n$. To see why, an increasing subsequence of length
$n-2$ using either of the first two entries must be $3,4,\ldots,n$.
It must use both $a$ and $b$, which occur only in the first two places.
That would force the excluded beginning $3,4$. Hence the entire suffix
must be increasing, which determines it uniquely. For $n=5$ the unique
member starting with $3,5$ is our opening example, $35124$.

On a correcting list the test $g_{1,2,a,b}$ and the zero function must
differ in at least three places, by the ambiguity argument on
page~\pageref{answer}. Each of these disjoint prefix classes therefore
requires at least two words outside $D_n$. Retaining all of $D_n$ in
a panel of distinct words costs at least
\[
             2\big((n-2)(n-3)-1\big)
\]
extra queries. At $n=9$ this is 82 extra queries, whereas Theorem~\ref{main}
needs only two when we choose the whole panel afresh.

\clearpage\markright{Counting the independent scores}
\subsection{Why is the dimension a sum of four squares?}\label{rankproof}
This is the only part of the argument that uses complex representation
theory. Extending scalars from $\Q$ to $\mathbb C$ preserves the rank,
since rank is determined by nonzero minors. We can therefore count
independent matrix coefficients over $\mathbb C$.

\lead{Split the representation.} A complex representation of a finite group admits
an invariant inner product by averaging, so invariant subspaces have
invariant complements. Between irreducibles a nonzero intertwiner
is invertible by its kernel and image, and an intertwining endomorphism
is scalar by subtracting an eigenvalue. These are the facts about
complete reducibility and Schur's lemma we use.

The columns of the evaluation matrix are the matrix coefficients of the permutation action
on ordered pairs of distinct letters. Reversing both pairs gives
the same column, so the ordering convention loses nothing. Split arrays indexed by such
pairs into symmetric and antisymmetric parts. The symmetric part
contains the letter representation via \(x_i+x_j\). The antisymmetric
part contains the standard representation via \(x_i-x_j\) on vectors
of sum zero. Both maps are injective on the stated spaces. The letter
representation splits as a trivial line and the standard representation.
The standard representation is irreducible since subtracting a transposed
copy of any nonzero vector of sum zero, using two unequal entries,
gives a nonzero multiple of a coordinate difference. Its translates span.

\lead{Identify the remaining pieces.}
The orthogonal complements within the two parts have dimensions
\(n(n-3)/2\) and \((n-1)(n-2)/2\), respectively. The algebra of
commuting endomorphisms has dimension seven. Its entries are constant
on the orbits of two ordered pairs, which are equality, reversal,
four ways to share a letter, and disjointness. By Schur's lemma the
dimension is the sum of the squares of the multiplicities of the
irreducibles. The trivial line and two standard copies account for
five. The two nonzero complements must therefore be irreducible,
inequivalent to one another and to the preceding summands.

\lead{Count the functions.}
Each distinct irreducible of dimension \(h\) contributes \(h^2\)
independent coefficient functions. Indeed, for unitary representatives
\(U,W\), average \(U(g) E W(g)^*\) over the group for a matrix unit \(E\).
The result intertwines the two representations. It vanishes for
inequivalent representations and equals
\(\operatorname{tr}(E)I/h\) when \(U=W\), by Schur's lemma and trace.
Reading the entries gives coefficient orthogonality. Equivalent copies
add no functions, since changing basis preserves the coefficient span.
Summation gives the stated $d_n$.

\lead{Where the selection problem enters.} A family in dimension $d$ in
which every $d$ members form a basis is often called \emph{full spark}
\cite{acm}. There are also constructions in orbits of group representations
\cite{mo}. Here each row must come from one actual permutation in a
specified representation. We need to select $d+2$ such rows. A generic
choice of vectors in the ambient space would not answer that question.

\clearpage\markright{Guide to the construction}
\subsection{How the construction fits together}\label{map}
There are two lists to keep apart. The \emph{panel} solves the problem
at the current size. The \emph{basis} obtained by a particular deletion
is what we pass on to the next size. We need that basis to retain extra
information. Simply choosing any successful panel supplies no proof that
we can keep going.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Letters & Construction & What passes to the next stage\\ \midrule
5--16 & Direct certificates & A basis at 16 with two tests\\
17--73 & 57 finite extensions & A basis at 73 with two tests\\
74 onward & One uniform step & A basis with five tests each time\\
\bottomrule
\end{tabular}
\end{center}
The two or five tests in this table are tools for the proof. They add no queries to
the panel. At 73 we keep the two tests and add
three further tests on the same basis. Detection by the first two implies
detection by the five together.

\lead{A first reading.} Read the brief argument about swaps in
Section~\ref{transfersec}, then the first page of Section~\ref{initial}
and the conclusion in Section~\ref{finish}. This explains what each
stage has to prove. The full argument follows the more general step
first so that its ideas can be reused for the finite range.

\medskip
\begin{center}
\begin{tabular}{@{}cl r@{}}
\toprule
Section & Question & Page\\ \midrule
2 & What property survives the deletion of two rows? & \pageref{transfersec}\\
3 & Which rows are new when a letter is added? & \pageref{quot}\\
4 & How do two relations give distinct directions? & \pageref{core}\\
5 & How do we realize the construction by permutations? & \pageref{boards}\\
6 & What prevents collisions on the old basis? & \pageref{old}\\
7 & Where do the independent choices come from? & \pageref{uniform}\\
8 & Why can all comparisons succeed at once? & \pageref{avoid}\\
9 & How is the initial basis certified? & \pageref{initial}\\
10 & How do we reach 73 letters? & \pageref{finite}\\
11 & What follows, and what did Lean verify? & \pageref{finish}\\
A & Can I check all 80 rows myself? & \pageref{fiveexample}\\
\bottomrule
\end{tabular}
\end{center}
\lead{A convention for the rest of the paper.} A \emph{word} is a
permutation written as a list. Calling words independent refers to their
evaluation rows. The \emph{label} of a word is its pair of relation
coefficients from page~\pageref{decode}. A comparison fails if a label
is zero or two required directions coincide.

\clearpage\markright{Reading the induction}
\pdfbookmark[2]{Reading the induction}{induction}
\subsection*{Why is the theorem hard to prove?}
If we could ask for arbitrary linear combinations of a basis of
$d$ replies, we could request their sum and their weighted sum with
weights $1,\ldots,d$. A mistake of size $e$ in basis reply $i$ would
give discrepancies $(-e,-ie)$. Their ratio would identify $i$.
A mistake in either extra reply would affect just one check.

But each question must name a permutation. Every basic test takes
values in $\{0,1\}$. For instance, the sum of all tests for positions
$(1,2)$ is 1 on every permutation. Summing $d$ rows gives $d$ in
those same columns. So even the first proposed extra question is
impossible. We must choose the basis and the two extra rows together.

\lead{What must survive a change of size?}
Imagine a basis as a list of independent readings. If two readings
are missing, the uncertainty is a function whose values on the basis
are zero except possibly at those two places. We need a way to
recognize every such nonzero function. The next section builds that
test by swapping two disjoint pairs of positions. Only terms involving both swaps survive. This makes it possible
to recognize the same test after adding a card.

\lead{Follow one step, from 16 to 17.}
Keep 22,067 basis permutations and append 17 to each. All these
arrangements leave 17 in the last position. They cannot tell us, for
instance, whether putting 17 first and 3 second earns a point.
The dimension rises to 28,818. We need 6,751 new independent readings,
plus two for correction. Choose 6,753 permutations that move 17.

\begin{enumerate}
\item Find two independent combinations of the new rows whose sums
can be expressed using old rows. Subtract those old expansions. This
produces two checks on the entire list.
\item Check the direction of every pair of coefficients. Two new
directions could coincide. An old one could also coincide with a new
one or disappear entirely when we subtract the expansions.
\item Keep the whole list for correcting errors at size 17. For the
step to 18, set aside two specially chosen new rows. The remaining
basis must again detect uncertainty in any two readings.
\end{enumerate}
The first two tasks give a theorem at one size. The third makes an
induction possible. Section~\ref{finite} handles this particular step.
Sections~\ref{transfersec}--\ref{avoid} prove a single step that works
at every size starting with 74.

\parthead{Two swaps}{What a basis must remember}{transfersec}
Consider the change in a score when we swap two positions. Would that
change be the same if we first swapped two other positions? The
difference between these changes is a useful way of isolating terms
that depend on both swaps.

\lead{A calculation.} Start with $12345$. Swap positions 1 and 2, and
independently swap positions 3 and 4. Ask whether positions 1 and 3
contain 1 and 3. On $12345,21345,12435,21435$ the four answers are
$1,0,0,0$. Their alternating sum is 1. A term that sees only the first
swap gives equal answers in the first and third places and equal answers
in the second and fourth places. Its alternating sum vanishes.

\subsection{Five mixed differences}
We now name positions starting at 0. A transposition in parentheses acts
on the right, so $PD$ means to swap positions in the list for $P$.
For a permutation $P$ take eight distinct positions named $0,\ldots,7$.
Write $D=(0\ 2)$, $E_i=(1\ i)$ for $3\le i\le7$, acting on positions
by right composition. Define
\[
 M_i(f)=f(P)-f(PD)-f(PE_i)+f(PDE_i).
\]
As in the example, a pair test cancels unless it sees both swaps.
Thus only the four assignments on their supports matter for each $M_i$.
Say that a basis has property $\mathcal M$ if some such $P$ and positions
detect every nonzero score supported on at most two words of the basis,
meaning that some $M_i(f)\ne0$. Equivalently, if $f_s$ is the score
taking value one on word $s$ and zero elsewhere on the basis,
the rows of $(M_i(f_s))_{s,i}$ are nonzero and every two are independent.
Indeed a score supported on the basis readings $s,t$ is
$f=a f_s+b f_t$ for $a=f(s)$ and $b=f(t)$. Its five test results
are the same combination of the two rows. They can all vanish only
for $a=b=0$ precisely when the two rows are independent. The support
condition here refers only to readings on the basis. The score may
take many other nonzero values elsewhere on the group.

\subsection{The step to be repeated}

\begin{proposition}\label{step}
Suppose $L\ge72$, $n=L+2$ and a basis on $L+1$ letters has
$\mathcal M$. There is a successful panel on $n$ letters containing
that basis with the new letter fixed. Two new words may be deleted
to obtain a basis with $\mathcal M$.
\end{proposition}
We prove this proposition in stages. Relabel old positions and images
independently, which only permutes the pair features, reordering positions
within a feature as necessary. Use residues modulo $L$ and a star $*$.
Arrange that the eight assignments at the reference permutation are
$r\mapsto r+b$ for $0\le r\le7$, $b=\lfloor L/2\rfloor+2$.
Write $N$ for the new letter. The following observation explains our
choice of five special pairs of new words.

\clearpage\lead{Why test sums as well as individual labels?}
We will discard one word from each of two pairs. If a test forces the
two scores in a pair to agree, their coefficients in a relation add.
We therefore arrange separation of those sums before making the deletion.
\begin{lemma}\label{transfer}
Write $R(U)$ for the two entries of word $U$ in a basis of relations
of a successful panel. Let $W_0$ send $*\mapsto N$, $N\mapsto *$
and $r\mapsto r+b$ on residues. Suppose the panel contains
\[
 W_i=W_0(N\ i),\qquad V_i=W_i D,\qquad 3\le i\le7,
\]
and that the five sums $T_i=R(W_i)+R(V_i)$ and all panel labels
are pairwise independent. Deleting $V_3,V_4$ gives a basis with
$\mathcal M$.
\end{lemma}
\begin{proof}
Keep the full panel for error correction. For the induction, delete
$V_3,V_4$ to form a basis $B$ of $d_n$ rows. This works because every
$d_n$ rows of a successful panel are independent. Here is the part of
$B$ that comes from the five pairs.
\begin{center}
\begin{tabular}{l|cc|ccc}
&\multicolumn{2}{c|}{One row retained}&\multicolumn{3}{c}{Both rows retained}\\ \hline
Before $D$ & $W_3$ & $W_4$ & $W_5$ & $W_6$ & $W_7$ \\
After $D$ & omitted & omitted & $V_5$ & $V_6$ & $V_7$
\end{tabular}
\end{center}

Take a score $f$ with at most two nonzero readings on $B$. Use $W_0$
as the new reference, with $D=(0\ 2)$ and $E_i=(N\ i)$.
The swaps $D$ and $E_i$ commute for each $i$ because their supports are disjoint.
The mixed difference compares the change under $D$ at two words.
\[
 M_i(f)=\bigl[f(V_i)-f(W_i)\bigr]
             -\bigl[f(W_0D)-f(W_0)\bigr].
\]
Suppose all five mixed differences vanish. At least one of the three
intact pairs has both readings zero, since two nonzero readings can
meet at most two pairs. This forces $f(W_0D)-f(W_0)=0$ and hence
$f(V_i)=f(W_i)$ for every $i$. This equality also holds for $i=3,4$,
even though the hypothesis on the support of $f$ says nothing about
the two omitted readings.

Now use both relations on the full panel. The contribution of the
first pair is $f(W_3)R(W_3)+f(V_3)R(V_3)=f(W_3)T_3$.
Doing the same for the second pair gives
\[
 0=f(W_3)T_3+f(W_4)T_4+
     \sum_{U\in B\setminus\{W_3,W_4\}} f(U)R(U).
\]
Every coefficient is now a basis reading. At most two are nonzero.
By the extra hypothesis on the sums, the displayed labels are nonzero
and any two are independent. Hence every coefficient vanishes. Since
$B$ is a basis, $f=0$. This proves property $\mathcal M$ for the next step.
\end{proof}
This argument only evaluates $W_0D$ and does not require it as a query.
Our objective below is to separate all labels including the five sums.

\parthead{Adding one letter}{The new rows after adding a letter}{quot}
Suppose we have a basis on $m$ letters and wish to add one more.
Write $n=m+1$, $L=m-1$ and call the new letter $N$. Think of an old
word as having $N$ appended at the end. A word moving
$N$ is called a move. Its mark is $(i,a)$ if $\pi(i)=N$ and
$\pi(N)=a$. All words fixing $N$ span a space $O$ of rank $d_m$:
their old coordinates remain, and the others reduce to zero,
constants or single assignments. A successful panel contains at
most $d_m$ such words, since one more gives a dependence on fewer
than $d_n$ rows. We seek a panel containing a specified basis
of $O$. This requires $q+2$ moves, where $q=d_n-d_m=2L^3+1$.

For example, in going from 16 to 17 letters, $L=15$ and $q=6751$.
We keep $22067$ rows and add $6753$ to reach $28820$. The count applies
at both finite and uniform sizes. The construction in Sections 3--8
will use $L\ge72$.

\lead{What does it mean to work modulo $O$?}
A relation on the new rows modulo $O$ is a combination whose sum belongs
to $O$. Expand that sum in the old basis and subtract the expansion.
This gives a relation on the full list. Its old coefficients are forced
because the basis expansion is unique. We must find exactly two
independent relations this way. We use $m$ for the old size in this section
only. The main difficulty is that a quotient relation determines
its coefficients on the inherited basis too. Sections 3--5 construct
the quotient relations while retaining choices in their lifts.
Section 6 uses those choices to treat pairs meeting the old basis.
\subsection{How the row and column equations fit together}

Index old letters by residues modulo $L$ and one symbol $*$.
For a move in cell $(i,a)$ use its remaining assignment matrix $P$,
omitting the assignments to and from $N$, with zero row $i$ and
column $a$. Project onto cell indicators and copies of $P$ at
both endpoints of the cell, one at position $i$ and one at
image $a$. These are pair features vanishing on $O$. To identify
the quotient relations on $q+2$ moves it suffices to obtain nullity
two on these features, since the quotient has dimension $q$.

\lead{The grid of marks.}
Each cell of this grid contains several possible moves. Within one cell
the mark has already used one old input and one old output. The remaining
bijection is a matching of $L$ rows with $L$ columns. We call this
smaller array the \emph{board} of that cell. An entry on the board
represents one possible assignment. A \emph{slot} is a place reserved for one whole
permutation in a cell.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Mark & Name & Role in a relation\\ \midrule
$(i,a)$, both residues & core cell & supplies a weighted table $X_{ia}$\\
$(i,*)$ & row spoke & cancels the sum over row $i$\\
$(*,a)$ & column spoke & cancels the sum over column $a$\\
$(*,*)$ & hub & balances the remaining totals\\
\bottomrule
\end{tabular}
\end{center}
The cells of residue pairs form the core. Use full affine permutation
bases on the remaining $L$ by $L$ boards in each spoke
$(i,*)$ or $(*,a)$ and at the hub $(*,*)$, but forbid a set $F$
of $5L-7$ residue assignments at the hub. Take the five cyclic diagonals with offsets $0$ through $4$
and omit seven entries. The allowed bipartite graph is connected since each line misses at most
five entries. Its margin equations have rank $2L-1$, since a dependence
on the row and column sums has opposite coefficients across every edge.
We construct explicit affine bases later. The hub basis has $(L-1)^2+1-|F|$ words.

Require zero total coefficient in each core cell and write $X_{ia}$
for its weighted sum of matrices $P$. Spoke coefficients with total
zero are determined uniquely by the negative row or column sums of
the $X_{ia}$, provided column $*$ of each row sum and row $*$ of each
column sum vanish. Indeed these are the missing lines of the spoke
boards and all margins already vanish. The hub must then supply
$\sum_{ia}X_{ia}$, whose two star lines vanish. It can do so uniquely
precisely if that sum vanishes on $F$.

\lead{How the star assignments reduce the number of variables.}
From now on, additions in residue indices are modulo $L$. Each cell
has its own coefficients in the relation we are solving for. Denote
an extra slot's coefficient by $z_{tw}$ and the sum of an original and
its possible extra by $F_w(i,a)$.
Use three slots $w=0,1,2$ per core cell. Prescribe the preimage
of $*$ as $a+w$, replacing $i$ by $*$, and the image of $*$ as
$i-w$, replacing $a$ by $*$. Both replacements occur together.
In row $i$ the left event is indexed by $a+w$, and in column $a$
the right event by $i-w$, interpreting replacements via the marks.
Both events have difference index $t=a-i+w$. For each $t\ne0,1$
add one extra per $w$ at $i=t+w,\ a=2t$, keeping the original
preimage but changing the image of $*$ to $a-1$. This is legal
and changes the right difference index from $t$ to 1.
Thus the two event families force $\sum_w z_{tw}=0$ on the three
extra coefficients at each $t$, by subtracting their totals at
index $t$. Conversely, under this condition combine each extra
coefficient with its original. Both changed and original right
events are common across the three extras, so the original equations
are restored. Prescriptions distinguish all slots in a cell.
Each row or column meets only boundedly many extras even when
doubling is not injective.

In detail the combined event equations are
\begin{align*}
 F_0(i,a)+F_1(i,a-1)+F_2(i,a-2)&=0,\\
 F_0(i,a)+F_1(i+1,a)+F_2(i+2,a)&=0 .
\end{align*}
Together with the cell equations they give the following general solution
\begin{align*}
 F_2(i,a)&=g_i+h_a+k_{a-i}+c,\\
 F_0(i,a)&=g_{i+1}+h_{a-1}+k_{a-i-1}+c+e,\\
 F_1(i,a)&=-F_2(i,a)-F_0(i,a),
\end{align*}
with $g_0=h_0=k_0=0$. Indeed substituting the cell equation into
the two event families makes $F_0(i,a)-F_2(i,a-1)$ constant in $a$
and $F_0(i,a)-F_2(i+1,a)$ constant in $i$. The means of these two sets of differences both equal $e$,
the difference of the grand means. Integrate the centered differences
around the cycles to get $g,h$. Then $F_2-g_i-h_a$ is invariant
under simultaneous translation, giving the displayed form uniquely.
Substitution proves the converse. Subtract the corresponding $z_{tw}$
on original slots with extras to get their actual coefficients.
The number of free variables is $D=3L-1+2(L-2)=5L-5$.
The total word count is
\[
 3L^2+3(L-2)+(2L+1)((L-1)^2+1)-(5L-7)=2L^3+3=q+2 .
\]

\clearpage
\subsection{Prescribing the relation plane}
\lead{Check the count before choosing coordinates.} There are $3L^2$
original core words and $3(L-2)$ extras. Each of the $2L$ spoke boards
has $(L-1)^2$ degrees of freedom after fixing its margins. One
reference word on each board accounts for the additional 1. The hub
loses a further $5L-7$ degrees of freedom because of its holes. That
explains the preceding word count.

There are $5L-5$ parameters left. The $5L-7$ forbidden entries at
the hub will each impose one equation. If we make them independent,
there will be two free parameters, exactly what the two checks require.
We first choose coordinates in which each equation is easy to realize.
Take coordinates
\begin{align*}
 G_i &=g_{i+1}-g_i+e=F_0(i,a)-F_2(i,a-1),\\
 J_a &=h_{a-1}-h_a+e=F_0(i,a)-F_2(i+1,a),\\
 K_s &=k_s-k_{s-1}+e=F_0(i,a)-F_2(i+1,a-1),\qquad s=a-i-1 .
\end{align*}
Use all $G_i$, all $J_a,K_s$ with nonzero index, $c=F_2(0,0)$,
and $z_{t0},z_{t1}$ for $t\ne0,1$. The average of $G_i$ gives
$e$, then integration gives all anchored variables. Each displayed
difference has $L$ choices of representatives. Replace a negative
combined coefficient by the positive sum of its two companions in
that cell. A positive combined coefficient uses the original slot
and its extra if present.

Here and throughout, a label is the pair of coefficients of a linear
form in free variables $X,Y$. Having two independent solutions for the
core and unique interpolations on the other boards gives the two
relation columns. In fact the features just used map the quotient
to a space of rank at least $q$, by nullity two, so this map is
injective on the whole quotient.

\lead{An example of the coordinate rule.}
In the equation for $G_i$, suppose we want a contribution of $-G_i$.
The defining formula gives $-F_0(i,a)+F_2(i,a-1)$. Since the three
coefficients at cell $(i,a)$ sum to zero, this equals
\[
 F_1(i,a)+F_2(i,a)+F_2(i,a-1).
\]
Thus three positive occurrences of an assignment implement a signed
difference. This is how the next section realizes linear equations
using only entries equal to 0 or 1. The freedom to vary $a$ lets us
repeat a contribution without reusing the same slot.

\setlength{\parskip}{0pt}\parthead{Separating the core labels}{Two relations with
distinct directions}{core}
The two free parameters will be $X,Y$. A word with coefficient
$xX+yY$ has label $(x,y)$. When $y\ne0$ we can divide by $y$ and
compare just $x/y$. This is the slope convention in this section.
We first design the equations, then show that permutations can realize
them for $L\ge72$.
\subsection{A sparse chain}
It helps to see why a chain is useful. If the first variable equals
$X$ and each successive one equals 13 times its predecessor, we have
coded their order by distinct powers of 13. We will bound all possible
digit differences by 12. This will prevent cancellation.

Here $F_w$ is the combined coefficient of original and possible extra. The actual
coefficients are $F_w-z_{tw}$ and $z_{tw}$ at the modified slots. There are $5L-5$
variables after the mark and star-event constraints. Give the following $3L-2$
variables successive values $13^b X$ starting at $b=0$ in the indicated order,
\[
 G_0,\ldots,G_{L-1},\quad J_{L-1},\ldots,J_1,\quad K_1,\ldots,K_{L-1}.
\]
For example, the first two equations are $G_1-13G_0=0$ and $G_2-13G_1=0$. Keep $c=Y$
free. For $2\le t\le L-1$ add
\[
 z_{t0}=-F_2(j,j)-3K_t,\qquad
 z_{t1}=-F_2(j',j')-3K_{t-1}.
\]
The diagonal arguments $j,j'$ may vary per occurrence. Require different arguments for
any two occurrences using the same $K$ marker. As before $z_{t2}=-z_{t0}-z_{t1}$.
These $5L-7$ equations indeed leave exactly two independent parameters.

\subsection{Why the slopes stay distinct}

Before specializing to powers of 13, write $P_b=\sum_{h=1}^{b} K_h$ with $0\le b<L$.
Expansion of the anchored differences gives
\[
 F_2(i,a)=Y+\sum_{h<i}G_h-\sum_{h=1}^{a}J_h+P_{[a-i]}-
 [a<i]\sum_{h=0}^{L-1}G_h ,
\]
where the first sum starts at zero and $[a-i]$ is the least nonnegative residue modulo
$L$. The separate factor $[a<i]$ equals 1 when $a<i$ and 0 otherwise. Indeed the
uncancelled terms in $e$ equal $-L e$ for $a<i$, and are zero otherwise. Also
$F_0(i,a)=G_i+F_2(i,a-1)$. Each of $F_2,F_0$ has $G$ coefficients in $[-1,1]$ and $J$
coefficients in $[-1,0]$. Normalize each actual coefficient by its nonzero $Y$
multiplier.

For unmodified slots, the normalized $K$ parts are prefixes or averages of two
prefixes. All unmodified forms are distinct. To see this in the original coordinates
$(g,h,k,e,c)$, the $g,h$ parts specify the pair $(i,a)$ for slot 2, $(i+1,a-1)$ for
slot 0, and the average of both for slot 1. These distinguish slot 1 from the other
types and distinguish its cells since adjacent unordered pairs determine their
starting point on the directed cycle. Anchoring at zero loses no information because
each total weight is one.

The only possible cross-type overlap is between slot 0 and the corresponding shifted
slot 2. Their difference is $K_{[a-i-1]}$, with $K_0=\sum G_h-\sum_{h=1}^{L-1}K_h$, a
nonzero form.

For each $t$ the modified words have the following normalized $K$ parts.

\begin{center}\begin{tabular}{ll}
 Word & Part \\
 Extra 0 & $3K_t$ \\
 Extra 1 & $3K_{t-1}$ \\
 Extra 2 & $3(K_t+K_{t-1})/2$ \\
 Original 0 & $(P_{t-1}+3K_t)/2$ \\
 Original 1 & $2P_{t-2}-2K_{t-1}$ \\
 Original 2 & $-P_{t-2}+3(K_t+K_{t-1})$ \\
\end{tabular}\end{center}

In the three corrected originals the $Y$ multipliers before normalization are
$2,-1,-1$ respectively. Every pattern has an entry outside $[0,1]$. The displayed
patterns distinguish all these words except the possible equal singleton markers,
whose diagonal arguments distinguish their $G$ parts.

Finally, the $G,J$ entries of each normalized form have absolute value at most three
by direct summation, and the $K$ entries have absolute value at most three by the
table. Twice a difference therefore has integral entries of absolute value at most 12.
Its least significant nonzero entry remains nonzero modulo 13 after dividing by the
corresponding power. Thus every slope stays distinct under the prescribed
specialization.

\subsection{Realizing each equation at a forbidden entry}
\lead{Why a forbidden entry implements an equation.}
At a forbidden hub entry the weighted sum of core tables must be zero.
Putting an assignment at that entry in a selected set of words makes
the sum of their coefficients zero. To realize a minus sign we replace
a term by the sum of the other two in its cell, using
$F_0+F_1+F_2=0$. To realize 13 we need 13 copies in distinct available
places. The rest of this section checks the space for these choices.

Each equation receives one hole $(u,v)$, meaning the entry $u\mapsto v$ must be
installed exactly in the contributing slots. Hole rows and columns refer to the
residue board. Say two holes conflict if they share either coordinate, allowing
equality. Distinct holes in one cyclic diagonal never conflict.

Use five diagonals for the following families. The hole of a chain equation is indexed
by the predecessor.

\begin{center}\begin{tabular}{ll}
 Predecessor or extra & Hole \\
 $G_i$ & $(i+6,i+6)$ \\
 $J_a$ & $(a+8,a+9)$ \\
 $K_s$, $1\le s\le L-2$ & $(s+11,s+13)$ \\
 $z_{t0}$ & $(u,u+3)$ \\
 $z_{t1}$ & $(u,u+4)$ \\
\end{tabular}\end{center}

In each extra family remove the two candidate holes conflicting with the negative
$K_1$ hole, globally. For an extra using marker $K_s$, forbid a conflict with either
chain hole using $K_s$ (including the incoming equation) and with the negative
$K_{s-2}$ hole if present (indices modulo $L$). In the second extra family also forbid
a conflict with the first extra using that marker, if present. Forbid $u=t+w,2t+w$ and
$v=2t,2t-1$ for its singleton $z_{tw}$. There are at most twelve forbidden choices per
extra in the remaining pool of $L-2$ holes.

For a fixed hole, at most $1+2+2+2=7$ extras violate the singleton restrictions, at
most six conflict with the three stated $K$-family restrictions on the $K$ diagonal,
at most one more at the boundary $J_1$, and at most two conflict with the previous
extra family of the same marker. Thus a matching exists in each family successively by
Hall. Indeed subsets of size at most $L-14$ have enough neighbors, and larger subsets
have all $L-2$ remaining neighbors. Install the singletons.

Use the following representation rule for a difference with cells $A,B$ in its formula above.

For a negative copy place the entry in slots $1,2$ of $A$ and slot 2 of $B$. For a
positive copy use slot 0 of $A$ and slots $0,1$ of $B$. This follows from the combined
cell sum being zero. In every placement exclude an original slot that has its own
extra, so no duplicate on an extra is required. No restriction applies to the other
slots in such a cell. For every slot used in cell $(i,a)$, avoid $u\in\{i,a+w\}$ and
$v\in\{a,i-w\}$ to prevent a collision with a mark or star assignment. These
exclusions suffice even when a star assignment was replaced.

\subsubsection*{All negative copies first}

Use the order $G,J,K$ by family. Within a family the holes are disjoint in both
coordinates. The following bounds count forbidden choices out of the $L$ choices for
the first cell of one copy.

\begin{itemize}
\item For $G_i$, the fixed row restrictions hold by the offsets in the table. There
are at most four variable mark or star exclusions ($a,a-1$ for $v$ and $a+1,a+2$ for
$u$), and at most three extra exclusions by the row. More explicitly, for $B=(i,a-1)$
in slot 2 the extra would have $t=i-2$.
\item For $J_a$, the fixed column restrictions hold. There are at most four varying
exclusions ($i,i+1$ for $u$, $i-1,i-2$ for $v$).

In column $a$ there are at most two solutions of $2t=a$, and per solution the affected
starting rows are $t+1,t+2$, costing four. At most two conflicting $G$ holes each have
one row, costing at most two choices of $i$ each.
\item For $K_s$ put $d=s+1$, so $a=i+d$. The two cells lie on diagonals $d,d-2$ with
starts separated by one row. The variable exclusions are at most eight
($i,i+1,a+1,a+2$ for $u$ and $a,a-1,i-1,i-2$ for $v$). An extra in slot $w$ on
diagonal $d$ has row $d+2w$. Thus an affected start is one of $d+2,d+4,d+1$. A
conflicting $G$ hole excludes at most two starts by its row. A conflicting $J$ hole
also excludes at most two by its column. There are at most two of each.

\end{itemize}
At least $L-19\ge53$ starts remain in every case. Within each equation repeated copies
interfere only at consecutive starts on a cyclic line. Any proper subset of a cycle
has an independent set of at least half its size by alternating along each remaining
path. A full cycle has $\lfloor L/2\rfloor$. Thus 13 copies fit.

\subsubsection*{Positive copies}

Place the successor terms in order by target family $G,J,K$, then place the three
positive marker copies per extra.

The following bounds count the choices ruled out at each step.

\begin{itemize}
\item The varying mark and star exclusions are at most eight. For target $G_i$ the
incoming hole has both coordinates $i+5$. For target $J_a$ the incoming hole has
coordinates $a+9,a+10$ except at $a=L-1$, where both are $a+6$. Thus all fixed
restrictions hold. At most six choices are excluded by extras for $G$ (one row), for
$J$ (one column), and for $K$ (two diagonals). On each diagonal there is at most one
extra per slot type.
\item Negative copies can interfere only via slot 1 in $B$. For each family there are
at most two conflicting negative holes, each with slot 1 on a single line of its type.
Each costs at most one choice if transverse. Here the lines are row, column and cyclic
diagonal, with every two of different types meeting exactly once. For $G,J$ no
parallel conflict occurs. The negative hole differs from the incoming one along the
same hole diagonal, except for $J_{L-1}$ where the two explicit holes have distinct
coordinates. For $K_s$ a parallel conflict would require the negative $K_{s-2}$ hole,
which differs from the incoming $K_{s-1}$ hole on the same hole diagonal whenever both
occur. At $s=1$ there is no negative $K_{L-1}$. For markers the matching excludes the
relevant conflict.
\item Earlier positive $G$ holes lie on one row each, all in one hole diagonal.
Earlier positive $J$ holes lie on one column each and all but one are in one hole
diagonal. For a transverse target these cost at most $2(2+3)=10$ starts, since either
of its cells may hit each conflicting line. Within either family distinct parallel
lines are disjoint.
\item For positive $K_s$ copies, positive $K$ terms at the same index are in mutually
nonconflicting holes by construction (the three repetitions for one marker are handled
together). Interference from a different index requires that index to be $s\pm2$, and
then only one of its two diagonals intersects the current pair. At each of those two
indices there is at most one earlier successor with one copy and one earlier marker
family with three copies that could conflict. Indeed markers in the same family have
disjoint holes. Thus there are at most eight further forbidden starts.

\end{itemize}
At least $L-8-6-6-10-8\ge34$ starts remain. As above, choose three nonadjacent starts
for each repeated marker.

\subsubsection*{Diagonal arguments and completion}

Finally each extra equation must place its hole in one $F_2(j,j)$. Avoid $j=4$ (the
only possible extra in this slot on this diagonal), and the at most four mark or star
exclusions. Only negative $G,J$ placements can interfere, since the sole $K$ negative
using diagonal zero is $K_1$, whose conflicts were removed globally from the extra
families, and positive copies avoid slot 2. These cost at most four $j$ values by
intersection. Earlier diagonal arguments conflict in at most two more values because
the extra holes come from two distinct diagonals. Forbid the one possible earlier
argument with the same marker. Limit usage to four arguments at any one cell, costing
fewer than $L/2$ more choices. This always succeeds.

A cell has at most four negative equations (one row, one column and two diagonal
indices), at most four positive successors by the same count, and at most four marker
equations. Within each such equation copies use disjoint cells. There are at most four
more placements for diagonal arguments. Thus each original slot has at most sixteen
prescribed residue assignments, each extra at most one. After the mark and star
prescriptions there remain at least $L-18$ unmatched rows and columns per slot.
Complete avoiding all other holes, possible by Hall since each remaining line omits at
most five entries. One can even reserve any legal disjoint switches on at most $L-28$
further rows per slot, with all four corners per switch outside the holes, before
completing.
These completions preserve all equations. The core directions
therefore remain distinct under every change of the reserved switches.
\setlength{\parskip}{1.7pt plus .6pt}\parthead{Realizing the rows}{From assignment
tables to actual permutations}{boards}
Section 4 settled the core. Each other board now has a prescribed
table with zero row and column sums. We need to express that table
uniquely as a weighted sum of permutation matrices whose weights sum
to zero.

\lead{The basic device.} Fix one allowed matching $I$. Each other
matching $P$ gives a table $P-I$ with zero margins. If these differences
form a basis, solve for their weights and put the negative sum of those
weights on $I$. For instance, the swap of two matched positions
contributes the block $\left(\begin{smallmatrix}-1&1\\1&-1\end{smallmatrix}\right)$.
The triangles below also let us handle nonsymmetric entries. Here $I$
denotes the matching after identifying each input with its matched image.
On every spoke use a matching $I$ containing every surviving edge
$r\mapsto r+b$. There is one remaining unmatched pair of endpoints on each spoke. On the
hub take the full translate as $I$. Identify vertices with their matched
images. Write $m$ for the number of raw generators on the board in
question, $(L-1)^2$ on a spoke and $(L-1)^2-|F|$ on the hub.
Work in the space of supported tables with zero margins.

\subsection{A basis of swaps and three-cycles}
On the hub label vertices $1,\ldots,L$ in increasing order of
their residue sources. On complete boards any order is allowed.
On the hub, if either direction between two vertices at ordinary distance $d$ is excluded, then
\[
 d\in B=[\lfloor L/2\rfloor-2,\ \lceil L/2\rceil+2]\cap\mathbb Z .
\]
Indeed one orientation has modular displacement $-b+u$ with $0\le u\le4$. There are at
most six exceptional distances, so in particular all edges at distance at most seven
are allowed.

Call an unordered pair symmetric if both directions are allowed, asymmetric if exactly
one is allowed. Omit pairs with neither edge. Every generator is the indicated
permutation matrix minus $I$.

\begin{itemize}\item Include a transposition on every symmetric pair.
\item For a symmetric pair $i<j$ with $j-i\ge2$ take the triangle $(i,k,j)$, where
$k<j$ is the largest symmetric neighbor of $i$ strictly between $i$ and $j$. This
exists by adjacency. Since at most six possible distances were skipped, $j-k\le7$, so
both shorter pairs are symmetric.
\item For an asymmetric pair $i<j$ take $k=i+\lfloor(j-i)/2\rfloor$ and orient the
triangle so as to use the allowed edge of the pair. Both shorter pairs are symmetric
since their lengths are below $\min B$.

\end{itemize}
On a complete board use the same rules with all pairs symmetric,
so the triangles are $(i,j-1,j)$.
These are a basis for the supported zero-margin space. Process unordered pairs in
decreasing order of length. On an asymmetric pair subtract the corresponding triangle
with coefficient the remaining allowed entry. On a nonadjacent symmetric pair subtract
its triangle with coefficient the remaining $(j,i)$ entry minus the remaining $(i,j)$
entry, then its transposition to clear the now equal entries. Shorter pairs are the
only other off-diagonal entries affected. At length one the remaining table is
symmetric by zero margins along a path, and transpositions clear it. The diagonal then
vanishes too. This uniquely determines the coefficients since the leading one or two
entries at each length above one admit a unique solution. The hub generator count is
\[
 m=(L-1)^2-|F|=(L-1)^2-(5L-7).
\]
Indeed a missing direction removes exactly one generator relative to the complete
board and no adjacent directions are missing.

For any such table $U$, \emph{each raw coefficient is at most $\sum_{i\ne j}|U_{ij}|$
in magnitude}. Track a single initial off-diagonal entry through the elimination. At a
nonadjacent pair its unit contribution to the triangle coefficient has modulus at most
one, as does its contribution to the transposition coefficient (the latter is the
prior upper entry). Its only propagated contributions are unit entries on two
subintervals $[i,k],[k,j]$, with signs. These two branches cannot both reach any one
positive-length interval because their interiors are disjoint. This proves the bound
by linearity, including at the final adjacent pairs where one takes just the upper
entry for each transposition.

\subsection{Triangular interpolation and independent choices}
We now recombine these differences without changing their span.
There is a reason for the unusual gaps 1 and 3. They give a recurrence
whose response to a change in one early coefficient can be tracked
through the whole list. Section 7 computes this response.
Write the generators in an order $D_1,\ldots,D_m$ in which terms at
distance at most three have disjoint supports. The ordering argument below gives such a list.
Take the actual affine basis
\[
 I,\qquad I+D_j+D_{j+1}+D_{j+3}\quad (1\le j\le m)
\]
omitting out-of-range terms. These are permutations by disjointness and give a basis
by triangularity. If $U$ has raw generator coordinates $q_j$, its coordinates on the
new differences satisfy
\[
 z_j=q_j-z_{j-1}-z_{j-3},\qquad z_j=0\ \ (j\le0).
\]
On the identity word the zero-total coefficient is $-\sum z_j$.

Apply this to the two right hand sides from Section 3 together, so
$z_j$ is a two-component label. At the five column spokes
$(*,i+b)$, $3\le i\le7$, put the transposition $(0\ 2)$ last.
Then the matching and last word are exactly $W_i,V_i$ of
Lemma~\ref{transfer}. The extra label $T_i$ is $-\sum_{j<m}z_j$.

\lead{Where the independent choices enter.} There will be three
row spokes per mixed difference. This leaves two available even when a
comparison forces us to fix the choices on one of them.
Use the fifteen row spokes $(r,*)$, $8\le r\le22$, assigning to each
$i=3+((r-8)\bmod5)$. Reserve the last two generators of each such
spoke for the differences of the transpositions $D=(0\ 2)$ and
$E_i=(1\ i)$ from $I$, in that order. Call an index eligible when
$1\le j\le m-L$ and the cycles at $j,j+1,j+3$ all avoid those four
vertices. Independently for every eligible index and spoke, take two
fair bits $\alpha_j,\beta_j$. Add $\alpha_j D_{m-1}+\beta_j D_m$
to that affine word. The result is still a permutation, and the
coordinate matrix stays triangular with unit diagonal.
Write $z_j$ for the original two-component label of word $j$ in the fixed core
coordinates, with $z_I=-\sum_j z_j$. Set
\[
 A_z=\sum_{j\ {\rm eligible}}\alpha_j z_j,\qquad
 B_z=\sum_{j\ {\rm eligible}}\beta_j z_j.
\]
Only the last two labels and the identity change, to
\[
 z'_{m-1}=z_{m-1}-A_z,\qquad
 z'_m=z_m+A_z-B_z,\qquad
 z'_I=z_I+B_z.
\]
Indeed the last two actual differences before switching are $D_{m-1}+D_m,D_m$. The
interpolated assignment table and coefficient total stay fixed. Every other moving
board is unchanged by these bits. The same formulas hold for the responses $R_j$ to
the first four raw coordinates and for the $Y$ coefficients.

\parthead{The old basis}{Keeping the old labels separate}{old}
Even perfect separation on the moving words would leave a problem.
When we lift the relations, an old label might vanish or coincide in
direction with another label. We show that the switches just introduced
make such coincidences rare.

\lead{The principle.} The sums obtained by selecting any subset of
$1,2,4,8$ are distinct. Their differences are signed sums. Thus the
probability of hitting a prescribed total with four independent fair
choices is at most $1/16$. We need the same principle after projecting
our two-component labels onto a line.
Call a list of scalars dissociated if every nonempty signed sum on
distinct indices is nonzero. We use the following criterion. All moving labels here
include the five extra
sums when testing directions. Fix the core and the orders before
drawing the independent bits.

\begin{lemma}\label{inherit}
Suppose all moving labels stay nonzero for every bit pattern.
For each $i$ and every two of its three designated spokes suppose
that for each nonzero real linear functional $u$ on the label plane,
one of the two spokes has $K$ eligible indices with dissociated
$u(z_j)$. Then the probability that a comparison involving an old
label fails is at most
\[
 n^8\sqrt{2\eta},\qquad \eta=(3/4)^{K/2}.
\]
\end{lemma}
\begin{proof}
For independent fair bits write $S=\sum_j(a_j\alpha_j+b_j\beta_j+c_j\alpha_j\beta_j)$
with arbitrary fixed coefficients. If $K$ of the $c_j$ are dissociated, the
probability of any specified value is at most $\eta=(3/4)^{K/2}$. Condition out the
other terms. By Cauchy and an independent copy of the $\alpha$ bits, conditioning on
$\beta$,
\[
 \Pr(S=s)^2\le\Pr(S(\alpha,\beta)=S(\alpha',\beta)).
\]
Given both $\alpha$ vectors, the $\beta$ bits at differing coordinates have at most
one joint solution by dissociation. Averaging $2^{-\#\{j:\alpha_j\ne\alpha'_j\}}$
gives $(3/4)^K$.

\lead{How a mixed difference enters an old label.}

Extend old basis dual scores as quadratic polynomials on old assignments. Their
evaluation on any move is defined by the same coefficients.

For each inherited word $s$ its label is
\[
 R(s)=-\sum_{U\ {\rm moving}} f_s(U)R(U),
\]
by applying each relation to this extended score. The identity is
independent of the chosen extension. Within a designated spoke, the contribution to
each such label has the form
\[
 C+\sum_j z_j(a_j\alpha_j+b_j\beta_j-M_i\alpha_j\beta_j)
\]
where the sum runs over eligible indices and $M_i$ is the corresponding mixed
difference of that dual score. Indeed the eligible word has all four straight
assignments and its label is unchanged. Its cross term is common to all completions by
quadraticity. The three changed labels multiply fixed scores and contribute only
linear terms. The contributions from distinct spokes add.

We do not condition the bits on successful moving comparisons. For any single dual
score, some $M_i\ne0$ by property $\mathcal M$. Against any moving label or transfer
sum, discard the at most one spoke whose bits affect the opponent and reveal
everything except two designated spokes for $i$. The opponent is nonzero by
hypothesis. The projection annihilating this opponent has dissociated mixed
coefficients on one of those two rows, bounding failure by $\eta$.

\lead{Comparing two old labels.}
A determinant is linear in either row separately. The difficulty is
that the same choices affect both rows. Make a second copy of one
group of choices and subtract the two determinant equations. This
reduces the comparison to the scalar estimate above.
For two inherited scores, choose $i$ and $h$ such that the two columns $w_i,w_h$ of
mixed differences for the score pair are independent. Arrange the labels as the two
rows of a matrix. Keep independent contributions $X$ and $Y$ of two spokes for $i$ and
two spokes for $h$ respectively, incorporating all fixed terms into $Y$. Mixed terms
of $X$ have the form $-w_i z_j^\top$, and likewise for $Y$ with $h$. If
$p_0=\Pr(\det(X+Y)=0)$, introduce an independent copy $X'$ and apply Cauchy
conditioning on $Y$. Bilinearity of the polar form gives, by subtracting the two zero
determinants,
\[
 \begin{gathered}p_0^2\le\Pr\big(B(X-X',Y)=\det X'-\det X\big),
 \\ B(C,D)=\det(C+D)-\det C-\det D.\end{gathered}
\]
Given $X$ and $X'$, this is a scalar condition on $Y$ whose mixed coefficients come
from the linear functional $z\mapsto B(X-X',w_h z^\top)$. If nonzero, the probability
is at most $\eta$. The probability that this functional vanishes identically is also
at most $\eta$. Test at any fixed nonzero $z$, condition on $X'$, and apply scalar
concentration to $X$ since $B(w_i v^\top,w_h z^\top)=\det(w_i,w_h)\det(v,z)$ is
nonzero as a functional on $v$. Thus $p_0\le\sqrt{2\eta}$.

There are $d_n+7<n^4$ labels including the five sums.
A union bound proves the claim.
\end{proof}

\setlength{\parskip}{0pt}\parthead{The uniform step}{Making room for independent choices}{uniform}
To use Lemma~\ref{inherit} we need nonzero moving labels and
many distinct subset sums in every projected direction. We now construct
the choices that provide both. Throughout Sections 7 and 8, $L=n-2\ge72$.
The symbol $p$ here counts slots. It will denote a prime only in the
separate finite construction.
We first make all placements and choose all orders. We then choose
integer weights that keep second coordinates nonzero. Finally we
choose independent fixed-weight subsets in the core and independent
bits on the designated row spokes. The two sources of randomness
will be analyzed in different orders.

\subsection{Rectangles}
On a two-by-two rectangle the two matchings differ by one
transposition. In the following counts a rectangle is \emph{legal} if
both matchings respect the fixed assignments and avoid the holes.
The \emph{weight} of a set of choices is the number crossed. Holding
this number fixed leaves freedom to choose which slots are crossed.
In a core slot we may reserve two rows $u,v$ and their translated
images $u+b,v+b$ and choose either the straight matching or the
crossed one on this rectangle. Use only rectangles outside the hole
set in all four corners. Omit sources $0,\ldots,7$ to keep the
prescribed transpositions separate.

Use 52 of the remaining sources in two classes of 26. Pair vertices across the classes
requiring both crossed edges of each rectangle to be allowed. A vertex has at most six
forbidden partners by the cyclic displacements corresponding to $u-b$ and $b-u$, $0\le
u\le4$, where $b=\lfloor L/2\rfloor+2$. Thus the bipartite minimum degree is at least
20 and Hall's condition holds (a set of size above 20 sees every vertex). The 26
rectangles have disjoint row pairs and disjoint column pairs.

Give four avoiding the rows and columns of the negative $K_2$ hole to the hub, then
eleven each to rows and columns. At most two candidates meet that hub exclusion and at
most seven of the eleven are lost to fixed exclusions on any spoke. Four candidates
per line suffice.

On a fixed line choose four candidates avoiding all fixed mark and star exclusions in
both slots 1 and 2, and all fixed holes of the parallel family there. This is
possible. In a row $i$ the fixed exclusions are row $i$ and columns $i-1,i-2$ plus the
negative $G_i$ hole and the incoming positive hole for $G_i$ if present. The positive
copy in slot 1 has the same row. In a column $a$ the exclusions are column $a$, rows
$a+1,a+2$ and the negative and incoming $J_a$ holes if present. Each fixed index
excludes at most one candidate and a fixed hole at most two. We use only unmodified
slots of each type.

For each of the four rectangles on a line there are at least $L-19$ legal slots 2.
Indeed variable marks and star assignments cost at most four cells, extras at most
two, diagonal arguments at most one. At most four holes in any one hole diagonal meet
the rectangle's rows or columns. The transverse $G$ or $J$ negative copies thus cost
at most four cells and the $K$ negative copies at most eight. Every transverse or
diagonal line meets the given line once. Here and below the extras bound uses
$i=t+w,a=2t$ for fixed slot $w$.

For the \emph{first} rectangle on the line there are also at least $L-32$ legal slots
1. The variable mark, star and extra exclusions cost six. The transverse family costs
at most four negative and five positive, allowing for the exceptional incoming $G$
hole for $J_{L-1}$. The diagonal family costs at most four negative, five positive
(including the exceptional incoming $J_1$ hole for $K_1$), and eight positive markers.

Reserve exactly $p=L-19$ slots of type 2 for each chosen rectangle and $L-32$ of type
1 for the first rectangle on each line.
For each hub rectangle take $p=L-19$ legal unmodified slots 2 on the cyclic diagonal
$a=i+1$. Indeed the marks and star assignments exclude at most eight cells there. Each
of the $G,J$ negative families excludes at most four more by hole conflicts. The only
possible $K$ negative on this diagonal is $K_2$ (the other index would be zero),
excluded by the hub choice. There is no diagonal argument here and at most one
modified slot of type 2. Hence at least $L-17$ remain. This diagonal is a matching.

For the first hub rectangle take $L+2$ further legal unmodified slots 2 outside these
$p$. To see there are enough, discard at most eight rows for the mark $i$, fixed star
image $i-2$ and fixed $G_i$ negative hole, costing at most two, two and four
respectively. Discard at most eight columns for the analogous restrictions $a,a+2$ and
$J_a$. Trim to $L-8$ remaining indices of each kind. In this square the only further
exclusions are modified slots (at most two on a line), diagonal arguments (at most
one) and $K$ negative holes (at most four holes on two diagonals each). Thus there are
at least
\[
 (L-8)(L-19)-p\ge L+2
\]
additional legal slots.
We impose no distinct-line constraint on these additional slots.

Install all these switches at the same time as those in the preceding paragraph. At
most twelve rectangles occur in any slot, on at most $24\le L-28$ rows. Fixed spoke
and hub switches, including those at the same cells, use disjoint rows and columns.
The completion argument is unchanged. On every board each of the four families of size
$p$ will have weight $\lfloor p/2\rfloor$. The additional $L+2$ locations on the first
rectangle permit a variable weight $t_H$ between zero and $L+2$ inclusive, in a fixed
order.

A switch contributes the corresponding transposition difference
times the slot label to the hub and its negative to the row and column
spokes. This holds because each installed rectangle avoids the missing position,
the missing image and both star lines. A family means one of the four sets of $p$ slots on a board.
The $L-32$ further slots of type 1 on each spoke use a weight $t$
between zero and $L-32$ in fixed order, chosen separately per line.

\subsection{Ordering the generators}
We promised in Section 5 that any two generators at distance at
most three in the ordering have disjoint supports. To prove this we
build a long initial list of swaps and insert the other generators
between them. Each conflict rules out only a few insertion gaps.
Place the four family transpositions first on each board. Through
position $L$ use only transpositions, excluding those used by any
transverse board (the opposite type of spoke or the hub for a spoke,
all spokes for the hub). Exclude adjacent pairs in positions 5 through
$L$ on a spoke. On designated row spokes number the four special
vertices $1,2,3,4$ in pair order for the generator construction only.
Reserve the required one or two terminal transpositions from Section 5.

Greedily grow a list of $14L$ transpositions avoiding the last three
supports. On spokes the used pairs and these supports cost at most
$20L$ candidates, adjacency costs at most $L$, and transverse
reservations at most 15. Avoid the two terminal reservations when
present and for the last three choices avoid their vertices, costing
at most $2+4L$ more. This works since $\binom L2>25L+20$.
The hub has at least $\binom L2-(5L-7)>20L+22$ transpositions,
enough with all transverse reservations. Append the terminal terms.
Insert remaining transpositions after the first $L$ but before any
terminal terms. There are at least $13L+1$ gaps. Each new term
meets at most $2L$ previous terms, each ruling out at most six gaps.
Inserting never makes old terms closer.
Insert triangles in batches of increasing length $r=j-i$. The available gap count at
the start of each batch is at least
\[
 \binom L2-L-1+\sum_{h=2}^{r-1}(L-h)-(5L-7).
\]

For a fixed vertex $v$, its appearances as $i$ or $j$ together number at most
$\min(2r,L)$. As $k$ for a symmetric pair it is used at most once per $i$, because $j$
must be the next symmetric neighbor after $v$ in that list. There are at most $r$ such
$i$. As $k$ for an asymmetric pair, it is used at most once per exceptional distance,
hence at most six times. Including transpositions, the incidence count at $v$ is at
most $\min(L+3r,2L+r)+6$.

Each new triangle uses three vertices and each conflict removes at most six gaps. It
therefore forbids at most
\[
 18\min(L+3r,2L+r)+108
\]
gaps.

The count allows for the loss of two terminal gaps and the
loss of at most one generator per hole. The lower bound on the
surplus is concave on each of $[2,L/2]$ and $[L/2,L-1]$. At the three
endpoints it is respectively
\[
 (L^2-49L-416)/2-2,\qquad (7L^2-426L-792)/8-2,\qquad L^2-62L-84,
\]
all positive and increasing from 72 onward.

On a designated row spoke exactly $4L-10$ transpositions touch the first four
vertices, and exactly $4L-14$ triangles do, since their smallest vertex must be at
most four. Each such generator invalidates at most three affine words, those starting
at its index, one earlier, or three earlier. This gives $m-L-3(8L-24)=N_0$ as a lower
bound. Each eligible word can indeed receive both changes simultaneously since their
supports are disjoint from each other and from its original difference. Triangularity
is preserved.

\subsection{How a change propagates through the recurrence}
For scalar calculations denote a component of $z_j$ by $a_j$ and
the corresponding component of its raw input by $q_j$. In this
section $R_j$ with a subscript denotes a four-component response,
distinct from the two-component relation label $R(U)$.
Put $c_0=1$, $c_j=-c_{j-1}-c_{j-3}$ for $j>0$ with negative indices zero. Changing the
first four raw coordinates gives response vectors
\[
 R_j=(c_{j-1},c_{j-2},c_{j-3},c_{j-4}),\qquad R_I=-\sum_{j=1}^m R_j.
\]
All first components are nonzero. Indeed $b_j=(-1)^jc_j$ has $b_0=b_1=b_2=1$ and
increases strictly thereafter, so the alternating sum through $m-1$ is nonzero.
Likewise the fourth component of $R_I$ is nonzero.

The first three components of the successive $R_j$ form the orbit of $(1,0,0)$ under
the companion matrix for $x^3+x^2+1$. No two are parallel. Otherwise a positive power
of the matrix sends the starting vector to a rational multiple of itself. Its first
three iterates including the start span, so that power is scalar. The polynomial has a
real root of modulus greater than one and two nonreal roots of smaller modulus (apply
the derivative test and the product of roots), a contradiction. For $j\ge4$ the first
plus second plus fourth components sum to zero. On the identity vector their sum is
$-1$, by the recurrence and the initial term, and the fourth component separates the
identity from $j\le3$. Thus all the responses are projectively distinct.
On the five special columns include also the response
$-\sum_{j=1}^{m-1}R_j$ for $T_i$. Its first and fourth entries
are nonzero by the same alternating sums, and its first plus second
plus fourth is $-1$. It cannot be parallel to the identity response
since equality would require $R_m=0$.

\subsection{Choosing the weights}
The next estimates keep the $Y$ coordinates away from zero. We
control the first few coefficients individually. For the rest a single
growing term in the recurrence dominates the combined error. The same
idea works for the hub with a different bound on its input.
On a complete board the raw coefficient of triangle $(i,j-1,j)$
equals $\sum_{k\ge j}(U_{ki}-U_{ik})$ by telescoping the differences
at nonadjacent pairs. This sharpens the general bound in Section 5.
In the scalar estimates below $D$ denotes a real amplitude. It is unrelated to the
swap denoted by $D$. Apply the recurrence to the $Y$ component $U$ of the negative
line sum. The sum of absolute $Y$ coefficients along any line is at most $4L+24\le5L$.
Indeed, at most six extras each replace an original by a corrected original and an
extra, increasing the bound by at most four. So each row and column of $U$ has
absolute sum at most $5L$. Triangle coordinates have magnitude at most $10L$. For a
nonadjacent transposition, only one triangle can contribute to the upper off-diagonal
entry, so its coordinate has magnitude at most $15L$. In general all coordinates are
bounded by $20L^2$ by the same entry calculation using at most $L$ triangles.

In the first $L$ raw coordinates there is no effect from transverse orientations. Each
switch in the line changes the assignment by exactly its selected transposition
difference. The four type-2 weights are fixed. Hence $q_1$ has the form constant plus
$2t$ and $q_2,\ldots,q_L$ are fixed.

In particular, $|q_h|\le15L$ for $5\le h\le L$.

Here are details controlling the entire tail with a single further exclusion. Let
$1.46<\lambda<1.47$ solve $x^3-x^2-1=0$. By partial fractions,
\[
 b_j=A\lambda^j+e_j,\qquad A=(3-2/\lambda)^{-1},\qquad |e_j|\le2\lambda^{-j/2}.
\]
Indeed the generating function is $1/(1-z-z^3)$, and each of the two nonreal roots $u$
of $x^3-x^2-1$ has modulus $\lambda^{-1/2}$ and negative real part. Its coefficient is
$(3-2/u)^{-1}$, of modulus less than one. In particular $1/2<A<1$.

Set $M=L-34$ and
\[
 D=\sum_{h=1}^M q_h(-\lambda)^{1-h}.
\]
For each $1\le j\le M$, vanishing of $a_j$ forbids at most one value of $t$, since
$c_{j-1}\ne0$. Exclude also $|D|<1$, costing at most one further integer because the
step is two. There are $L-31>M+1$ choices. This selects $t$ independently on every
line before choosing any type-2 orientations.

For all $j>M$,
\[
 \left|\frac{a_j}{(-\lambda)^{j-1}}-AD\right|
 \le 2\sum_{h\le j}|q_h|\lambda^{1-h}\lambda^{-3(j-h)/2}
     +\sum_{M<h\le j}|q_h|\lambda^{1-h}
 < 1/3 .
\]

To see the last inequality, for $h\le4$ bound the first term by
$160L^2\lambda^{-3(M-3)/2}$, for $5\le h\le L$ bound both terms together by
$15L\lambda^{-M}(2/(1-\lambda^{-1/2})+1/(1-\lambda^{-1}))$, and above $L$ by
$60L^2\lambda^{-L}/(1-\lambda^{-1})$. Substitution of $L=64$, $\lambda=1.46$ suffices
since each bound decreases. This proves nonvanishing on the tail.

For the identity, sum the signed geometric main terms through $m$ or $m-1$ but
estimate each recurrence kernel separately. Write $S_k=\sum_{r=0}^k c_r$. Then
\[
 |S_k-A(-\lambda)^k\lambda/(1+\lambda)|\le 1+2/(1-\lambda^{-1/2})<14.
\]
Thus $\sum_{h=1}^m S_{m-h}q_h$, divided by $(-\lambda)^{m-1}$, is within
\[
 280mL^2\lambda^{1-m}+
 (15L\lambda^{-M}+20L^2\lambda^{-L})/(1-\lambda^{-1})<1/10
\]
of $AD\lambda/(1+\lambda)$, again sufficient. The identical estimate with $m-1$
replacing $m$ handles the five sums $T_i$. This proves the assertion even though the
late coordinates may still change with transverse orientations.
\lead{The separate estimate at the hub.}
On the hub, let $U$ be the $Y$ component of the positive sum of core tables. Its
absolute entry sum is at most $5L^3$, by the bound $5L$ on total absolute coefficients
per line and at most $L$ assignments per slot. Hence all raw coordinates are bounded
by $5L^3$. In positions $1,\ldots,L$ only $q_1$ varies with $t_H$, with step one.
Other early coordinates are fixed independently of orientations because all four hub
weights on the $p$-sets are fixed and all transverse contributions are late.

Use $M=L$ and the same $D=\sum_{h=1}^M q_h(-\lambda)^{1-h}$ as above. The first $M$
coefficients $a_j$ forbid at most $L$ weights, and $|D|<1/2$ forbids at most one more.
This leaves a weight out of $L+3$ choices. For $j>M$ the error in
$a_j/(-\lambda)^{j-1}$ compared with $AD$ is at most
\[
 5L^3\lambda^{-L}\left(\frac{2}{1-\lambda^{-1/2}}+\frac1{1-\lambda^{-1}}\right)<1/10
\]
by the identical geometric sums. The identity comparison with $AD\lambda/(1+\lambda)$ has error at most
\[
 70mL^3\lambda^{1-m}+5L^3\lambda^{-L}/(1-\lambda^{-1})<1/10.
\]
Both bounds follow already at $L=64$ with $\lambda=1.46$, then decrease. Both main
terms have magnitude greater than $1/10$.
\clearpage\subsection{Why the last three labels remain nonzero}
The gap of $L$ at the end of the eligible range now does the work.
A change supported only at indices $j\le m-L$ has a much smaller
effect than the leading term at $m-1$ or $m$. We use this comparison
twice, once on a label coordinate and once on a response coordinate.
We chose the weights before using the two extra switches on a
designated row spoke. Only three labels on such a spoke can now change.
Here we check that even the largest possible change cannot cancel the
coordinate we just protected.

On each designated row spoke use the previous weight choice on the unswitched words.
This can be done independently of all bits. The previous tail estimate, with $|D|\ge1$
and leading factor greater than $1/2$, gives $|Y_j|>\lambda^{j-1}/6$ at $j=m-1,m$. For
$I$ it gives $|Y_I|>\lambda^{m-1}/6$ since $\lambda/(2(1+\lambda))-1/10>1/6$. The same
lower bounds hold for the magnitude of the first component of each of these three
original response vectors. For the nonidentity responses use
$|c_{j-1}|\ge\lambda^{j-1}/2-2\lambda^{-(j-1)/2}$, and for the identity use
$|\sum_{r=0}^{m-1} c_r|\ge\lambda^{m-1}\lambda/(2(1+\lambda))-14$.

The absolute impulse coefficients satisfy $|c_r|\le\lambda^r$ by induction. Thus
either scalar quantity at any original nonidentity index $j$ is bounded above in
absolute value by $20L^2\lambda^j/(\lambda-1)$, using the raw coordinate bound in the
preceding estimates. Even twice the sum through $m-L$, divided by $\lambda^{m-2}$, is
at most
\[
 \frac{40L^2\lambda^{3-L}}{(\lambda-1)^2}<10^{-4}.
\]
This follows already at $L=64$ with $\lambda=1.46$ and decreases. Hence all three
changed labels retain their nonzero $Y$ coefficients and all three changed responses
retain nonzero first components. All earlier ones are unchanged. These conclusions
hold uniformly over the remaining orientation draws.

\lead{What we can now take for granted.}
Every choice left to make gives actual permutations. The two relations
still hold, and the coordinates protected above are nonzero. It
remains to rule out proportional labels. The following distinction is
useful when reading the probability estimates.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & What it measures in Sections 7 and 8\\ \midrule
$z_j$ & two coefficients of word $j$ in the relations\\
$R_j$ & response to changing four initial inputs\\
$m$ & number of raw differences on the board\\
$N_0$ & lower bound on eligible indices on a designated spoke\\
$p=L-19$ & number of available slots per family\\
$\lambda$ & growth factor of the recurrence in absolute value\\
\bottomrule
\end{tabular}
\end{center}
The four-component $R_j$ records how a two-component label can
\emph{change}. Testing the responses first will allow us to identify
one family of choices capable of separating two given labels.
\parthead{Simultaneous success}{Why one choice can pass all comparisons}{avoid}
The choice is random only to prove existence. We bound the chance
that \emph{some} required determinant vanishes. A bound below one leaves
at least one choice with no failure. We can reveal the choices in
different orders when bounding different events.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Comparison & Reveal first & Remaining freedom\\ \midrule
Two moving labels & switches on the row spokes & fixed-size subsets\\
An old label is involved & fixed-size subsets & switches on the row spokes\\
\bottomrule
\end{tabular}
\end{center}
\subsection{Moving labels}
Draw all the size-$p$ families independently and uniformly at the
fixed weight, independently of the row bits. First test the response
vectors after the bits are applied. Put
\[
 k=\left\lfloor \lceil N_0/6\rceil/2\right\rfloor.
\]
Fix any line through the origin in $\mathbb R^4$ and any offset. For one group of
independent fair bits $\xi_j$ on all eligible indices, the probability that
\[
 \sum_j \xi_j R_j
\]
lies in that affine translate of the line is at most $2^{-k}$. The target may depend
on variables independent of these bits.

\lead{Why two windows?} We will find two blocks of indices whose
nonzero signed sums point in disjoint sets of directions. A prescribed
line can therefore obstruct at most one block. On the other block at
most one subset sum lands on a given translate of that line.
To see this, take every sixth eligible index in sorted order starting with the first,
keeping the first $2k$ of this subsequence. Its consecutive index gaps are at least
six. Split it in order into two windows of $k$ terms each. On the first three
coordinates of $R_j$, the companion matrix $C$ of $x^3+x^2+1$ acts by stepping from
$j$ to $j+1$. In the cyclic basis $e_1,Ce_1,C^2e_1$ identify these vectors with
$1,\theta,\theta^2$ and extend linearly. The polynomial has no rational root, hence is
irreducible, and the projected $R_j$ corresponds to $\theta^{j-1}$. The real embedding
evaluates $\theta$ at $-\lambda$ and a nonreal embedding evaluates it at a root of
modulus $\lambda^{-1/2}$.

For a nonempty ternary sum of those powers within a window, with coefficients in
$\{-1,0,1\}$ and least and greatest nonzero indices $u,v$, let $H$ be the ratio of the
absolute values of its real and nonreal evaluations. In the real evaluation the last
term dominates, and in the nonreal evaluation the first term dominates. Relative to
those terms the remaining absolute sums are at most $\lambda^{-6}/(1-\lambda^{-6})$
and $\lambda^{-3}/(1-\lambda^{-3})$ respectively.

In particular both evaluations are nonzero, and
\[
 \tfrac12\lambda^{v-1+(u-1)/2}<H<3\lambda^{v-1+(u-1)/2}.
\]
Two sums from opposite windows cannot be parallel, since both endpoints increase by at
least six and $\lambda^9>6$. Parallel rational vectors would have identical ratios.
Thus at least one window has no nonempty ternary difference lying in the target
direction, even if the projection of that direction is zero. Fix all bits outside that
window. At most one of its $2^k$ choices hits the target. This proves the estimate
while allowing independent bits at all eligible indices.

Only pairs on the same designated spoke involving at least one changed response need a
new response test. Against a fixed earlier response vary $\alpha$ for $m-1$ or $m$ and
$\beta$ for $I$, conditioning on the other group. For the pair $(m-1,m)$ condition on
$\alpha$ and vary $\beta$ on the second word. For $(m-1,I)$ or $(m,I)$ condition on
$\beta$ and vary $\alpha$ on the nonidentity word. In every case one target is fixed
and nonzero and the other response is a fixed vector plus or minus the random sum just
analyzed. There are at most $3m$ such pairs per designated spoke. Their union costs at
most $3mL\,2^{-k}$.
Condition on any bit pattern passing this test. All responses are then pairwise
nonparallel within each board and all first components are nonzero. On a spoke its $Y$
coefficients are still independent of its own four fixed-weight draws, as the changes
to the labels use only fixed linear combinations.
\lead{Recovering the chosen subset from its sum.}
For each spoke family the resulting sum of $X$ coefficients over swapped slots
determines the chosen subset uniquely. Indeed the difference between two such sums has
$K$-part a signed sum of distinct prefixes $P_s$ with multipliers in $\{-1,0,1\}$
summing to zero, since $s=a-i$ varies bijectively.

At the largest differing index $s$ (necessarily positive), the coefficient of $K_s$ is
$\pm1$. For $1\le r<s$ that of $K_{s-r}$ has magnitude at most $r+1$. In the lower
$G,J$ powers each coefficient has magnitude at most $s+1$ by the expansion of $F_2$ in
Section 4. Relative to the leading power of 13, all lower contributions combined have
magnitude at most
\[
 \sum_{r\ge1}(r+1)13^{-r}<1.
\]
This also covers index zero through the weight constraint.

For a hub family on $a=i+1$ the $K$ part cancels at fixed weight. Write
$e_a\in\{0,1,-1\}$ for the subset difference by column, with $\sum e_a=0$, and let $c$
be the least differing column. The coefficient of $J_h$ is $-\sum_{a\ge
h}e_a=\sum_{a<h}e_a$. Thus the leading nonzero power is $J_{c+1}$, with coefficient
$\pm1$, since $J_1$ is the highest $J$ power and $c\le L-2$. At $r$ places below that
power within the $J$ block, coefficients have magnitude at most $r+1$. In the $G$
block each coefficient has magnitude at most $L-c$ by the number of differing terms
and the individual bound one. Its highest power is already $L-1-c$ places lower. As
before $\sum_{r\ge1}(r+1)13^{-r}<1$ proves the assertion.

\lead{Turning injectivity into a probability bound.}
Use a hub family whenever a hub word participates, and otherwise
use a spoke family except in the already settled core comparisons.
For a same-board comparison expose the transverse choices first.
Because the two $Y$ coordinates are nonzero and the responses
nonparallel, for some family the determinant has nonzero slope
as a function of its chosen $X$ sum. That family can be selected
before exposing any of the four own draws. For different boards
or against a core word, use the first family and condition on the
one possible intersection with the opponent's line. A hub family
lies on a matching and so also has at most one such intersection.
The other label is then fixed when all remaining families except
the selected one are revealed. The nonzero first response component
and the opponent's nonzero $Y$ again give a nonzero slope.
These arguments cover $T_i$ since it sees only its column.
By injectivity at most one remaining subset fails. Even after
conditioning on one orientation the number of possible subsets is
at least $\binom{p-1}{\lfloor p/2\rfloor-1}$, all equally likely.
Including the sums there are $\binom{2L^3+8}2<3L^6$ comparisons.
Thus the moving failure probability is at most
\[
 3mL\,2^{-k}+
 \frac{3L^6}{\binom{p-1}{\lfloor p/2\rfloor-1}},\qquad m=(L-1)^2.
\]

At $L=72$ we have $N_0=3313$, $k=276$, and these terms are
below $2^{-255}$ and $2^{-10}$. They decrease since $N_0$ grows by
$2L-26$ and the binomial denominator grows by a factor at least $3/2$.

\subsection{Projections for the inherited words}
For this part expose the orientations first, leaving all bits
independent. A common invertible rescaling of the label plane
preserves the tests in Lemma~\ref{inherit}.
Scale the $X$ coordinate of the entire plane by $13^{1-3L}$. For each of the fifteen
unswitched designated spokes write $z_j$ for its relation vector, $q_j$ for its raw
coefficients and
\[
 t=A\sum_{h=1}^m q_h(-\lambda)^{1-h}.
\]
Both coordinates of $q$ have absolute value at most $20L^2$. Indeed every normalized
core slope before specialization has digits of magnitude at most three, and
$3\sum_{a=0}^{3L-3}13^{a+1-3L}<1$. Thus the $X$ coordinate in absolute value is
bounded by the absolute $Y$ coordinate on each core label. The spoke raw bound using
absolute line sums applies.

Consequently $\|t\|_\infty\le80L^2$ and $|t_Y|>1/3$ by the choice of $D$ and the bound
on the omitted tail after $M=L-34$ in Section 7 (at most $.036$ before multiplying by
$A$). The impulse formula gives
\[
 \|z_j/(-\lambda)^{j-1}-t\|_\infty
 \le 20L^2\lambda^{1-j}
 \left(\frac2{1-\lambda^{-1/2}}+\frac1{1-\lambda^{-1}}\right)
 <320L^2\lambda^{1-j}.
\]

\lead{Why slopes suffice.} The vector $t$ approximates the direction
of every sufficiently late label on its spoke. Two separated directions
cannot both be nearly annihilated by the same normalized projection.
Require that the fifteen slopes $t_X/t_Y$ be mutually separated by at least
$\delta=13^{-L}/(1000L^2)$. For any pair, expose everything except the first family on
one row. This variation leaves the other row and its own $Y$ component fixed, changing
only its first raw $X$ coefficient. Unequal choices move this coefficient by at least
$.8\cdot13^{-L}$ since the largest differing $K$ power is at least $13^{2L-1}$ before
scaling and $\sum_{r\ge1}(r+1)13^{-r}<.2$. The resulting slope spacing exceeds
$2\delta$ because $A>1/2$. So the simultaneous failure probability is at most
$105/\binom{p}{\lfloor p/2\rfloor}$. This estimate uses orientations alone.

For any two of these spokes and any linear functional $u$ with $\|u\|_\infty=1$, one of the two satisfies
$|u\cdot t|\ge\delta/(1440L^2)$.
Indeed the determinant of their two $t$ vectors has magnitude at least $\delta/9$, and
this follows by solving the two equations for $u$. On the selected row, for every
$j\ge12L$, the error in the projected scaled label is at most one percent of this
lower bound. It suffices that
\[
 640L^2(1.46)^{1-12L}<13^{-L}/(144000000L^4),
\]
which holds at 72 and becomes stronger by ratios. Therefore the magnitudes $|u\cdot
z_j|$ increase by a factor greater than two at each gap of at least two, since
$.99(1.46)^2/1.01>2$. Among the eligible indices at or above $12L$ one parity supplies
at least $K=\lceil(N_0-12L)/2\rceil$ terms. These projected labels are dissociated,
meaning every nonempty signed sum with coefficients $\pm1$ on distinct selected
indices is nonzero.

\lead{Combining the bounds.}
Here $K$ is at least 1225 at $L=72$ and grows by at least 53
per step. Thus the bound in Lemma~\ref{inherit} is below $2^{-70}$
and decreasing. The probability of failing the slope separation
test is below $2^{-40}$ and decreasing by the same binomial estimate.
Adding these two bounds and the two moving bounds gives less than
one. We have used separate conditional estimates for the two types
of comparison, without conditioning either source of randomness
on joint success. There exists one realization satisfying every comparison.
Lemma~\ref{transfer} now completes Proposition~\ref{step}.

\setlength{\parskip}{1.7pt plus .6pt}\parthead{The first panels}{The first panels and
a starting basis at 16}{initial}
We have proved that the construction can repeat indefinitely once
we reach a suitable basis at 73. We now return to the beginning of
the induction. There are two tasks at size 16. We need a successful
panel for recovery, and a basis with a stronger detection property to
pass to size 17.
Call a basis \emph{ready} if two mixed differences detect every
nonzero score supported on at most two basis readings. Both tests use
the same reference $P$ and swap $D$. The other two swaps share one
position, and both are disjoint from $D$.

The finite induction supplies the hypothesis of
Proposition~\ref{step}. Rename positions so that $D=(0\ 2)$ and the
other two swaps are $(1\ 3)$ and $(1\ 4)$. Whenever there are at least
eight positions, choose three more, named $5,6,7$, keeping $P$ and $D$
fixed. The five tests then use
\[
 \underbrace{(1\ 3),\ (1\ 4)}_{\text{original two swaps}},
 \qquad \underbrace{(1\ 5),\ (1\ 6),\ (1\ 7)}_{\text{additional swaps}}.
\]
If all five differences vanish, the first two vanish. Readiness gives
$f=0$ for a score with at most two nonzero basis readings. Thus the
same basis has $\mathcal M$ without changing any query. At 73 letters
this lets us invoke Proposition~\ref{step} with $L=72$. Lemma~\ref{transfer}
explains why the construction returns five tests at the next size.
Independent relabelings of inputs and outputs preserve both properties.

\subsection{Direct certificates through 13}
For $5\le n\le13$ the finite data give $d_n+2$ actual words.
For clarity, one can replay the underlying finite claim on the
integer indicator matrix alone. Choose independent feature columns
of the first $d_n$ rows by exact elimination. Require $d_n$ pivots.
Solve for the two last rows in that basis and test the determinants
of Section 1, including the two terminal directions. Equivalently,
one may produce the normalized relation vectors and test that their
sum on each feature is zero, with a separate basis rank test.
Over a field, giving a right inverse certifies full row rank.
If all deletions have full rank in a prime field, each has a nonzero
integral minor over the rationals. These observations allow the
compressed exact checks in the modules \emph{Five} through
\emph{Finish21}. The panel sizes in order are
\[
 80, 209, 460, 893, 1580, 2605, 4064, 6065, 8728.
\]
At 12 the field has order $8{,}388{,}593$. The supplied score columns
evaluate to an identity followed by two rows with nonzero entries
and strictly ordered ratios. At 13 the first 6,063 rows are a basis
on the old letters fixing the new letter. Testing the next 2,663
basis rows against features that vanish on those inherited rows
proves the increase in rank. Two further words complete the panel.

\subsection{Passing to prime squares}
A vanishing residue can be misleading. For example, 5 vanishes
modulo 5 but survives modulo 25. We will use nonzero determinants
modulo a prime square, taking care that nonzero elements in this
ring need not be invertible.
The earlier certificates cover $5$ through $13$. For $14,15,16$ we use a
prime $p=8{,}388{,}593$ and its square $m=70{,}368{,}492{,}519{,}649$.

We use the same field for the basis tests, then perform the relation
tests in $R=\mathbb Z/p^2\mathbb Z$ with $p=8{,}388{,}593$.
An ordinary field test loses some of the directions in these panels.
\begin{center}
\begin{tabular}{r|r r r r}
$n$ & New basis rows & Total basis & Queries & Ties modulo $p$\\ \hline
14 & 3,457 & 12,183 & 12,185 & 11\\
15 & 4,395 & 16,578 & 16,580 & 16\\
16 & 5,489 & 22,067 & 22,069 & 28
\end{tabular}
\end{center}

The last column counts unordered pairs whose label determinant vanishes
modulo $p$. All these determinants survive modulo $p^2$. The new method
keeps the existing field rank checks and only lifts the relation columns.
This permits all three panels to retain their original terminal queries.
\begin{lemma}
Let $A$ be an integral matrix with trivial left kernel modulo a prime
$p$. Its left kernel over $R=\mathbb Z/p^2\mathbb Z$ is trivial.
\end{lemma}
\begin{proof}
If $xA=0$ in $R$, reducing gives $x=0$ modulo $p$. Write $x=py$ in $R$.
Then $pyA=0$ implies $yA=0$ modulo $p$, hence $y=0$ modulo $p$.
Thus $x=0$ in $R$. This is the content of \textit{Lift23}.
\end{proof}

\paragraph{Verification of the panels.}
Retain the preceding basis, fixing the last position. The new rows are
independent over $\mathbb F_p$ on columns that force the last position to
move.

The three checks in \textit{Shell14}, \textit{Shell15} and
\textit{Shell16} verify right inverses on these columns. Since the old rows
vanish there, a dependence first loses its new coefficients. Restriction to
the old positions then forces all remaining coefficients to vanish. The
initial basis is the checked 13-letter basis. The lemma gives the same
zero-kernel property over $R$.

For the full list, the two columns $u,v$ in the supplied tables have zero sum on
each cell of the pair table. Their last two rows are $(1,0),(0,1)$.
Thus they span all relations over $R$ by subtracting the combination
matching the last two entries. The certificates verify that $u_t+v_t$
is a unit and that $s_t=v_t/(u_t+v_t)$ has distinct representatives.
Consequently
\[
 u_iv_j-u_jv_i=(u_i+v_i)(u_j+v_j)(s_j-s_i)\ne0
 \quad\text{for }i\ne j .
\]
Suppose a dependence remains after deleting $i,j$. Clear
denominators and divide the resulting integer coefficients by their
greatest common divisor, so that the dependence is primitive. Extend
by zeros and reduce modulo $p^2$. The two deleted coordinates show by
the adjugate identity that the determinant kills both coefficients, hence
every entry. If the nonzero determinant has additive order $k$ in
$\Z/p^2\Z$, then $k>1$. An integer multiple of the determinant
vanishes exactly when that integer is divisible by $k$. Every original
integer coefficient would therefore be divisible by $k$, contrary to
primitivity. Repeated permutations would contradict independence.

Different scores must then disagree in at least three places. Otherwise
one can form a reply within one error of each score. Conversely, fewer
than $d_n+2$ queries cannot leave $d_n$ independent readings after
two erasures. This proves optimality.

\clearpage\subsection{Readiness at 16}
The panel property alone does not give readiness. We will
certify it by replacing two basis rows by two test functionals. If this
replacement is a basis for every choice of the two rows, the tests
detect a score supported on any such pair.
Take the first 22,067 basis readings at 16. On the reference permutation
with one-line notation
\[
 P=(10,14,8,13,3,2,9,7,12,4,0,6,5,11,1,15)
\]
use input transpositions $D=(1\ 4)$, $E_0=(15\ 12)$ and $E_1=(15\ 5)$.
Define the two mixed differences
\[
 M_i(f)=f(P)-f(PD)-f(PE_i)+f(PDE_i).
\]

\lead{What the two replacements do.}
Let $s,t$ be two basis positions. Keep all the other evaluations and
replace these two by $M_0+M_1$ and $M_0+2M_1$. These combinations
vanish whenever both tests do. Conversely their difference recovers
$M_1$, so they retain the information in the two original tests.
For example, a score vanishing on the retained rows can have only
$f(s)$ and $f(t)$ left to determine. The determinant check below says
these two numbers are uniquely determined by the two combinations.

\begin{theorem}
If a score has at most two nonzero readings on this basis and both
mixed differences vanish, it is identically zero.
\end{theorem}
\begin{proof}
The two columns in the seed certificate represent $M_0,M_1$
modulo $p^2$. More precisely the kernel checks their combinations
with weights $(1,1),(1,2)$ by adjoining six evaluations and checking the
resulting zero sums on every pair. Their two-row determinants are nonzero.
For any pair of basis positions replace the readings by these combinations.
Any primitive integer relation on the replacement list, after reduction
and substitution, gives a relation on the original basis. The latter is zero
by the lemma. At the replaced positions the adjugate argument now shows
the determinant kills the two replacement coefficients, then every other
coefficient. Primitive descent proves independence over $\Q$. Choose the
pair to contain the support of the score. It vanishes on the replaced
basis, proving the claim.
\end{proof}

\parthead{The finite step}{From 16 to 73 letters}{finite}
\begin{theorem}
For $17\le n\le73$, given a ready basis on $n-1$ letters there is
a successful panel on $n$ letters containing that basis with the new
letter fixed. Deleting two of the moving words leaves a ready basis.
\end{theorem}
The proof has the same outline as the uniform step. At these smaller
sizes the spacing estimates of Section 7 need not hold. We instead use
checked tables to certify ranks and distinguish the labels. The point of
the tables is to establish the hypotheses of a single implication at each
size. They do not assume that the desired panel exists.

\lead{Reading the finite argument.}
We isolate two free coordinates in the relations (Sections 10.1--10.3),
explain why modular computations describe the same rational relations
(10.4), and separate the labels by independent choices (10.5--10.7).
Here $m$ is a small test modulus, $p$ a prime specific to a board, and
$w$ a block width when we count the choices.
We construct the moving words first with all switches off. We certify
two rational relations modulo the inherited span, convert them into
integer pairs and then vary individual words. The resulting choices
need only have positive probability of simultaneous success.
\subsection{Rank from assignments involving the last letter}

Put $L=n-2$. The old alphabet consists of residues modulo $L$ and
a star $*$. The added letter is $N$. Copy the old basis fixing $N$.
These rows span the fixed-last space since the restricted features are
old features, their sums or zero. Its codimension is $q=2L^3+1$.

A word moving $N$ has mark $(i,a)$ if $i\mapsto N$ and $N\mapsto a$.
Set $P_{ia}$ equal to its remaining assignment matrix with missing
lines padded by zeros. Cell totals and the entries of the sums of
these matrices over each fixed $i$ or fixed $a$ are pair tests
vanishing on the old space. We build $q+2$ moves with a two-dimensional
kernel on these tests. Their rank modulo the old space must then be
exactly $q$. Every relation on the tests lifts uniquely using the old basis.

In each residue cell use three original words, indexed by $w=0,1,2$.
The preimage of $*$ is $a+w$ and its image is $i-w$. If $a+w=i$,
fix $*$ instead. For $t\ne0,1$ add an extra in each of
$(i,a)=(t+w,2t)$ retaining the preimage and changing the star image
to $a-1$. The remaining assignments are the fixed data in the core masks. Require the
following weighted sums to vanish.
\begin{itemize}
\item Each residue cell total.
\item The star column in each matrix sum at $i$, and the star row
in each sum at $a$, using only the residue cells.
\item The total matrix at the $H=5L-7$ holes $(u,v)$ with
$L[(v-u)\bmod L]+u<H$.
\end{itemize}
The other cells are spokes $(i,*),(*,a)$ and the hub $(*,*)$.
Use a matching and a basis of differences of matchings on their
$L$ by $L$ boards, excluding holes on the hub. The spoke targets
are the negatives of the corresponding residue sums. The hub target
is the total of the residue matrices. These are exactly the unique
solutions on the remaining boards. The star equations remove the
missing lines, and zero cell totals give zero margins. The hub
condition is precisely the hole test. The word count is
\[
 3L^2+3(L-2)+(2L+1)(1+(L-1)^2)-H=q+2 .
\]

\subsection{Fixing two coefficients to determine the rest}
A \emph{pin} is one designated word whose coefficient we specify.
If setting both pins to zero leaves only the zero relation, two
relations with the same pins must coincide. The dimension count in
the next subsection will also show that any two prescribed values
are possible.
A supplied bit mask at each assignment lists the core slots using it.
A union and an overlap test on every input and output line verify
that the slots are permutations. The star and mark checks are on
these same masks. The two pins are the last two core slots in
lexicographic order with the extras last. For some integer
$2\le m\le7$ we test that the core equations, with both pins set to
zero, have only the zero solution modulo $m$.

Match each extra to the original it modifies. In the two star tests
compare the aggregate weights at difference $t$ (preimage minus input
mark, or output mark minus image). Original terms have the same
difference on both sides. Extras replace the second difference by 1.
Thus the three extra coefficients at each $t\ne0,1$ sum to zero.
Their original images and replacement images are respectively common
within the triple, with common output mark. Absorb them into the
originals. Writing $A,B,C$ for the resulting arrays at offsets $0,1,2$
gives
\begin{align*}
 A_{ia}+B_{ia}+C_{ia}&=0,\\
 A_{ia}+B_{i,a-1}+C_{i,a-2}&=0,\\
 A_{ia}+B_{i+1,a}+C_{i+2,a}&=0 .
\end{align*}
The first two equations give $A_{ia}=u_i+C_{i,a-1}$. Substitution into the
third gives $A_{ia}=v_a+C_{i+1,a}$ for a column parameter $v_a$.
Consequently $C_{i+1,a}=C_{i,a-1}+u_i-v_a$. Closing these diagonals
gives $\sum_i u_i=\sum_a v_a$. One may choose all $u_i$, all
$v_{a\ne0}$ and the first row of $C$ freely, with the two free
entries per extra triple. Substitution proves the converse over
any commutative ring. There are $5L-5$ parameters.
The holes and pins give as many equations. Their checked matrix
has a right inverse modulo $m$, so the map on this finite module is
bijective. In particular there is no primality premise on $m$.

Separate integral tables give a pair of solutions to the core
equations with nonzero pin determinant. For both components we
check each of the three families of sums and every hole. The hole
lists are compared with the assignment masks, including a strict
order check to exclude repeated slots.
\subsection{Board rank and exact extension}
The core calculation is only half of the rank argument. On each
remaining board we first eliminate the raw columns and then check
that the edits used to turn them into actual words preserve the rank.
In this subsection $[u<v]$ means 1 if $u<v$ and 0 otherwise. We use
the same convention for the membership test $[j\in F]$.
In local coordinates of a matching the other words differ from the
identity by permutations on $L$ points. The raw columns are cycle
differences. Each of the three designs per size has a checked pivot
order. Assign height zero to diagonal entries and to pairs within a
single designated eleven-letter block. Other entries $(u,v)$ have
height $2|u-v|+[u<v]$. Each column begins with an edge of maximal
height. For every positive-height edge attaining a column maximum,
a table at that edge names this column. In a nonzero relation, choose
a column of largest positive height among those present, if one
exists. Its first edge can occur in no other present column since
that column would have the same height and the table would name
both. The coefficient must vanish. Any
residual eleven-letter blocks have a checked integer left inverse.
This proves independence of the raw matrix over every prime field
and also over arbitrary residue rings. On the hub the words avoid
the prescribed holes. The board sizes are checked separately.

\lead{Why the changes to columns preserve independence.}
Each ordinary column can absorb later columns on disjoint supports,
making an actual word. Active boards also have two blocks of length
67 for $n<28$, and 99 otherwise, and two terminal transpositions.
For a block with tap set $F$, column $j$ is replaced by
\[
 G_j + G_{j+1}+G_{j+3}+[j\in F]G_0 ,
\]
omitting missing terms. Here the $G$ are raw differences. The bit
masks of all terms in one column are checked disjoint. If the
resulting matrix is $D=AE$ with raw matrix $A$, the edit matrix
$E$ has an ordinary triangular part with diagonal one. After
eliminating it, the only nontrivial equations in its kernel are
\[
 z_j=-z_{j-1}-z_{j-3}\quad(j>0),\qquad z_0+\sum_{j\in F}z_j=0,
\]
with negative indices zero. Write $h_j$ for the solution of the
first recurrence with $h_0=1$. The tap tables satisfy
$1+\sum_{j\in F}h_j=\pm p$ for the same private prime $p$ on both
blocks of a board. These primes exceed 7 and differ from $2^{61}-1$.
Thus every board has trivial kernel modulo $m$. Given a relation
with zero pins, the preceding core argument forces zero core, and
board independence then forces every coefficient to vanish. The
reference word at each board is covered by the zero cell total.

\lead{Passing from the modular check to rational relations.}
Write $Q_j$ for the $q+2$ moving words and $j_0,j_1$ for the pins.
The probes are the assignments
\[
 (i,N)\mapsto(N,a),\qquad (i,j)\mapsto(N,b),\qquad
 (j,N)\mapsto(b,a),
\]
with old indices and distinct inputs and outputs in each pair, reversing
the order of both pairs when required. Each forces $N$ to move. They
give exactly the cell totals and the two families of remaining
assignment sums. In particular the test $N\mapsto N$ is excluded.
\begin{lemma}
Suppose the probe equations, together with zero values at two designated
indices, have trivial kernel modulo some $m>1$. Then the two values can
be prescribed arbitrarily over $\Q$ in a unique probe relation.
\end{lemma}
\begin{proof}
A nonzero rational kernel vector with both values zero would give a
primitive integral one, nonzero modulo $m$. Let $V$ be the kernel of
restriction of scores to words fixing $N$. Restriction is onto by extending
coefficient arrays by zero. The dimension formula gives
$\dim V=d_n-d_{n-1}=2L^3+1$. Map $x$ to
\[
 \left(\sum_j x_j\,\mathrm{ev}_{Q_j}|_V,\ x_{j_0},\ x_{j_1}\right)
 \ \in\ V^*\times\Q^2 .
\]
All probes belong to $V$, so this map is injective. Equal dimensions
give surjectivity. Take the first component zero and prescribe the
last two. Uniqueness follows from the rational kernel argument.
\end{proof}

For the two pinned extensions the prescribed integral core values
are attained everywhere by core uniqueness over $\Q$. This follows
by clearing denominators and passing to a primitive vector if two
extensions disagree. At a boundary board the reference coefficient
is minus the sum of the others, so its equations take the form
$Dx=b$ with $b$ the appropriate signed sum of integral core assignments.

The next elementary fact controls denominators. It is what lets
the finite checks use small residues in place of a long table of
rational coefficients.
\begin{lemma}[Saturation]
Let $A$ have finitely many integral columns. If its kernel is trivial
modulo every prime, then $Ay$ integral for rational $y$ implies $y$ integral.
\end{lemma}
\begin{proof}
Choose the least positive $d$ with $z=dy$ integral. If $p$ divides $d$
and is prime, then $Az=dAy$ vanishes modulo $p$. Hence $p$ divides
every entry of $z$, contradicting minimality of $d$. Thus $d=1$.
\end{proof}

Since $A(Ex)=b$, the lemma gives integrality of $Ex$. The ordinary
coordinates are then integral by triangularity. In each feedback
block one obtains $z_j-h_j z_0\in\Z$ and $\pm p z_0\in\Z$. The
terminal coordinates are integral after removing ordinary contributions.
Thus a single product $S$ of the distinct private primes clears every
coordinate, including the reference by balance. We use the corresponding
integer relations throughout.

\subsection{Certifying the residue pairs}
There are two uses of modular arithmetic here. One common prime
checks separation among fixed labels. Each active board also has its
own prime, used to isolate its contribution to signed sums. Both
checks must refer to the integer relations just constructed.
Set $P_0=2^{61}-1$. The supplied pairs have the prescribed scaled
core modulo $P_0$, zero board totals and the required responses
$Dx=b$ modulo $P_0$. At $P_0$ each board matrix $D$ remains injective,
and the known scaled core determines its right hand side. Thus the pairs equal the
integer relations there.
To determine the residue on an active board at its own prime $p$
the verifier uses the stronger response equality modulo $p^2$.
\begin{lemma}
Suppose $p>1$, all feedback blocks have checked modulus $p$, and
modulo $p^2$ we have $D=AE$ with $A$ injective. If $Dx=Dy$ modulo $p^2$ for
integral vectors, then $x=y$ modulo $p$.
\end{lemma}
\begin{proof}
Work modulo $p^2$. Then $E(x-y)=0$. Triangular elimination gives zero
ordinary and anchor differences. Within each block the differences
satisfy $z_j=h_jz_0$ and $\pm pz_0=0$, so $p(x-y)=0$. In the integers
$p^2\mid p(x_j-y_j)$ implies $p\mid x_j-y_j$.
\end{proof}

At every other private prime of the group the scaled core vanishes
and the feedback multiplier is a unit. Injectivity on this board
therefore forces zero residues.
At the board's own prime check that the two selected lists have
residues $h_j c_0$ and $h_j c_1$ respectively with
$\det(c_0,c_1)\ne0$ modulo $p$. These comparisons now hold for the
same two exact integer relations. A single response calculation
modulo $P_0 p^2$ supplies both projections on each active board.
The responses are differences of permutation tables with zero
row sums, so agreement off the diagonal suffices.

\subsection{Why the projected subset sums are distinct}
We seek many labels whose projections have distinct subset sums.
On each selected board we arrange a sequence in which each term
outweighs all its predecessors together. The different primes will
then keep cancellations on different boards from masking one another.

Relabel old inputs and outputs independently. Use the reference
translation $r\mapsto r+b$, $b=\lfloor L/2\rfloor+2$, with star fixed,
$D=(0\ 1)$ and $E_i=(2\ \,3+i)$. Give each $E_i$ a group of $B$
boards, with width $w$ and $K=Bw$ as follows.
\[
 (B,w)=
 \begin{cases}
 (\min(20,2\lfloor(n-5)/2\rfloor),24)&n<28,\\
 (10,48)&n\ge28.
 \end{cases}
\]
Use row marks $t$ and column marks $t+b$ for $3\le t\le B+2$.
Odd $t$ goes to group 1, even to group 0. Within a group use
distinct primes. The selected words in each block are numbered
$0,3,5,7,\ldots,2w-1$. Their four necessary assignments agree with
the reference. The magnitudes $|h_j|$ at these indices start at 1 and
at least double. Their sums are $72{,}581{,}631$ and
$6{,}747{,}757{,}084{,}228{,}260$, respectively, below each
corresponding prime.

\lead{How one prime isolates one board.} For any nonzero real
linear functional on the plane there is a primitive
integer covector killing all rational vectors in its kernel. Take the
normal to a rational kernel line and divide out the common factor, or
use the first coordinate if there is no such line. On each board
at least one endpoint survives under this covector modulo $p$. Select
that block. A vanishing signed sum of projected labels implies a
vanishing sum under the integral covector. Reduce this integral equality directly
modulo the chosen board's prime $p$. Only the chosen board survives, giving a signed sum of its
$h_j$ equal to zero modulo $p$. By the mass bound it is zero over
the integers. Each magnitude exceeds the sum of the preceding ones,
so every sign vanishes. Thus we have $K$ dissociated projections.
The same proof holds on any subset of boards.

Switch every selected word on both blocks independently by two fair
bits $\alpha,\beta$ controlling $D,E_i$. The swaps use disjoint positions, so their
changes to the assignment matrix add. This adds multiples
of the plain transposition differences to other generators and keeps
the basis invertible. If $A=\sum\alpha z_j$ and $C=\sum\beta z_j$
over both blocks on a board, the changes at its plain $D,E_i$ and
identity words are $-A,-C,A+C$. All other moving labels are fixed.
\subsection{One draw for three families of comparisons}
We now count bad pairs of labels. A pair can contain two old words,
one old and one moving word, or two moving words. All three estimates
refer to the same random choices. We will add them without assuming
that the three kinds of failure are independent.

Let $f_i$ be the old dual scores, one at reading $i$ and zero at
the others. The vectors $u_i=(-M_0 f_i,-M_1 f_i)$ are nonzero and
pairwise independent by readiness. For each old dual score choose once and for all
a quadratic extension to $n$ letters.
Its inherited label is minus the sum of its values on the moves
times their labels. Each switch pair contributes a function of its
own two bits. Its mixed coefficient in group $g$ is $u_{ig}z_j$
since only features involving both switched pairs survive the mixed
difference. The anchor corrections are linear.

A scalar function of two independent uniform bit vectors consisting
of arbitrary pure terms plus $k$ products $\alpha_j\beta_j$ with
dissociated coefficients has each atom at most
$\eta(k)=(3/4)^{k/2}$. Indeed square the probability and copy
$\alpha$ conditionally on $\beta$, using Cauchy--Schwarz.
Equality of the copies forces at most one choice of $\beta$ at
indices where the copies differ. The mean of $2^{-\#\mathrm{differences}}$
is $(3/4)^k$. One can first expose bits outside a chosen block.

\textbf{Two inherited labels.} Stack them as rows of $X+Y$ with
independent contributions by group. Their mixed matrices are
$u z_j^\top$ and $v z_j^\top$ for independent columns $u,v$.
Copy $X$ holding $Y$ fixed. The probability of singularity squared
is at most the probability that
\[
 B(X-X',Y)=\det X'-\det X,\qquad
 B(A,C)=\det(A+C)-\det A-\det C.
\]
If $z\mapsto B(X-X',vz^\top)$ is nonzero, the scalar bound on
$Y$ gives $\eta(K)$ conditionally. Otherwise fix a nonzero $z$
and expose $X'$. The exceptional equation on $X$ costs at most
$\eta(K)$ since $B(uy^\top,vz^\top)=\det(u,v)\det(y,z)$.
The resulting bound is $\sqrt{2\eta(K)}$.

\textbf{One inherited label.} Use a nonzero component of its $u_i$.
Expose the opposing moving label by removing its board in that
group, or any one board if unaffected. Expose the other group too.
Here we count only comparisons with a nonzero opposing label. A perpendicular projection gives
$\eta(K-w)$ conditionally. The projection and selected blocks may
depend on the exposed bits.
\subsection{Closing the induction}

Let $W_2$ translate each residue $r$ to $r+b$ and interchange $N$ with $*$. Put
$W_i=W_2(N\ i)$ for $i=0,1$, and $V_i=W_i(5\ 6)$ for $i=0,1,2$.
The two column spokes and hub contain these pairs. For labels $R$
form $T_i=R(W_i)+R(V_i)$ and $S=\sum_i R(V_i)$. Add the five
directions $T_0,T_1,T_2,S,T_2-S$ to the comparisons. This gives
$M=2L^3+8$ moving entries. All fixed entries are nonzero and
pairwise independent by reduction at $2^{61}-1$. The products of private primes and the feedback
multipliers are units there.

\textbf{Moving comparisons.} Count zero labels separately. In each
remaining comparison involving a changing label, vary one sum
affecting only one operand. For two anchors on the same board use
$A$ against $-C$, or vary the other sum in $A+C$ against either
negative sum. Freeze the opponent and skip it if zero. Project
perpendicularly, or along any nonzero functional for a zero test.
Choose a surviving block and expose the other bits. By dissociation at most one of the
$2^w$ outcomes gives the forbidden value. With $d=d_{n-1}$ the
failure probability is bounded by
\[
 \binom{d}{2}\sqrt{2\eta(K)}+dM\eta(K-w)+6B(M+1)2^{-w}
 \ \le\ 0.6+0.001+0.3<1 .
\]

The three bounds follow by fourth powers, squares and clearing
denominators for each size in \textit{Cost24}. No event is
conditioned on earlier success. A zero inherited label already
causes a failed inherited pair. At $n=17$, for example, $d=22067$,
$B=12$, $K=288$ and $M=6758$.

\lead{Recovering the two tests for the next size.} The last step
is the finite analogue of Lemma~\ref{transfer}. This time there is
one intact pair. Its difference need not be zero. Instead we absorb
it into the labels of the two members of that pair.
Choose a successful outcome. Delete $V_0,V_1$. Use $W_2$ as reference,
with common transposition $(5\ 6)$ and the two others $(N\ 0),(N\ 1)$.
Take a score supported on at most two readings of the remaining basis.
If both new mixed differences vanish, then
$f(V_i)=f(W_i)+f(V_2)-f(W_2)$ for $i=0,1$. The six terms of the
two relations belonging to these pairs reduce to
\[
 f(W_0)T_0+f(W_1)T_1+f(V_2)S+f(W_2)(T_2-S).
\]
For example, the coefficient of $f(V_2)$ collects all three $R(V_i)$.
This explains the extra comparisons involving $S$ and $T_2-S$. All other
retained labels are unchanged. Their separation forces both possible nonzero
readings to vanish, hence the score is zero. This proves
readiness and the theorem. \hfill$\square$

\parthead{Conclusion}{What the construction proves}{finish}
The initial certificates give the panel property through 16 and
readiness at 16. The finite theorem gives both conclusions successively
at each size through 73. At 73, retain the two detecting tests and add three as in Section 9.
Proposition~\ref{step} with $L=72$ gives a successful panel at 74 and
a basis there with $\mathcal M$. That basis is exactly the input
required for $L=73$, which takes us to 75. Repeating this step covers
every larger size.
The two-deletion argument proves optimality and completes the proof
of Theorem~\ref{main}.

\lead{The information recovered.} Fix any $n\ge5$ and one of the panels
whose existence we have proved. Each allowed score gives a list of
$d_n+2$ rational totals. Any two different functions disagree in at
least three places. Given at most one wrong entry, the two checks on
page~\pageref{decode} recover the correct list. Every other evaluation row
is a combination of the basis rows, so the list determines the value
at every permutation.

\subsection{The statement checked by Lean}
In \emph{Literal} the coefficient array is indexed by all ordered
quadruples. Only $i<j$ and $a\ne b$ occur in evaluation, so adding
unused coordinates preserves all row relations. The predicate requires
one injective list and then quantifies over all subsets of its indices
of cardinality $d_n$. The declaration in \emph{Universal45} is
\[
 \mathrm{PermRecovery.solution} \ :\
 \forall n\in\mathbb N,\quad 5\le n\longrightarrow
 \mathrm{Independent.literal}(n).
\]
The optimality statement follows by the recovery equivalence. The
formal derivation uses exact finite sums and rational linear algebra.
The exposition above uses equivalent descriptions in several places,
including the complex representation proof of the dimension formula.
In Section 8 the separation of the two windows uses complex embeddings
and spacing six. The Lean proof in \emph{Windows} and \emph{WideCosts}
uses the weaker spacing of 36, giving 46 terms per window at $L=72$.
Its probability estimate still suffices for simultaneous avoidance.
For slope separation the formal proof only needs comparisons within
each designated triple, which the bound for all pairs covers.

\subsection{Following the finite certificates}
For $17\le n\le73$ use the files indexed by size. The
\emph{Cert29} and \emph{Numeric30} modules give core permutations,
rigidity and integral labels. The \emph{RawData31} modules supply
raw column ranks. The \emph{Top39} and \emph{Seal39} modules check
physical positions, donor assignments and residue pairs, including
all fixed direction comparisons. The \emph{Cells40} modules check
that each list of contributions to an assignment includes every
edge exactly once, by injection and equality of finite cardinalities.
The \emph{Rhs41} modules give the prescribed signed core sums.
The \emph{Layer45} modules check the response equations as follows.
For each column compute the edited coefficient from the two input
components, compare it to a supplied cache in raw order, and sum
the cached entries at each off-diagonal cell. The two components
share a natural number $x+2^w y$. At most 255 terms, each bounded
in the first component by 102 times its input bound, enter one sum.
The bounds $255\cdot102\cdot2^{64}<2^{80}$ and
$255\cdot102\cdot2^{174}<2^{192}$ prevent carry for ordinary and
active boards respectively. The computed pairs are reduced and
compared in both coordinates. These checks cover 4,959 boards
and 12,920,950 off-diagonal cells.

\clearpage\markright{The formal evidence}
\lead{Scope.} This is an existence proof. The positive probability
argument does not export a fast panel generator. The decoder assumes
one possible error among otherwise exact rational answers. The theorem
gives no stability guarantee for widespread measurement noise.

\subsection{How to inspect the verification}\setlength{\parskip}{0pt}
On 20 December 2026 a clean Lean 4.12.0 build of 1,448 project modules
accepted both final statements. Their recorded dependencies were
\emph{propext}, \emph{Classical.choice} and \emph{Quot.sound}.

\lead{Where to read the statement.}
Open the following files in a text editor.
\begin{itemize}
\item \emph{Basic.lean} defines a word as a permutation, and a score as
a sum of coefficients indexed by pairs of positions and their images.
\item \emph{Literal.lean} asks for a single list of distinct permutations.
For every choice of $d_n$ indices, the corresponding evaluations must be
linearly independent over $\Q$. This is the first assertion of Theorem~1.
\item \emph{Model.lean} defines the score space as the image of the
coefficient map. The definition \emph{Corrects} says that a received list
within one error of each of two scores forces equality of the two functions.
The definition \emph{Optimal} includes the lower bound for arbitrary lists.
\end{itemize}
\lead{How the size ranges fit together.}
The file \emph{Prefix45.lean} starts with the panels through 16 and a
ready basis there. The file \emph{Universal45.lean} successively applies
the finite step for $17,\ldots,73$. Its declaration \emph{through73}
certifies both the panels so far and readiness at 73.
The declaration \emph{all\_sizes} in \emph{Prefix45.lean} splits on
$n\le73$. For larger $n$ it invokes \emph{tail19} in \emph{FullStep19.lean}.
Finally \emph{solutionOptimal} uses the equivalence between the panel
criterion and optimal recovery.

\lead{What to inspect without compiling.}
The log \emph{strict46.log} ends with the dependencies of \emph{FullCertificate} and
\emph{EndToEnd} and the success marker. A separate pair of modules,
\emph{review46.lean} and
\emph{Coordinates46.lean}, compares the formal statement with one
using explicit zero--one coordinates. That check used existing imports
and is separate from the 1,448-module build.

\lead{Reproduction.} Follow \emph{REPLAY.md} for a fresh build. The
hash check and arithmetic replay alone do not recompile the theorem.

\lead{Provenance and availability.}\label{disclosure} Jonathan Hollin directed the
project through prompts. AI systems developed the arguments, wrote the Lean
code and drafted the paper. The contributor does not claim independent
verification. The recorded build covers the formal statements.
\href{https://doi.org/10.5281/zenodo.25777440}{Zenodo, 10.5281/zenodo.25777440} hosts
\texttt{permutation-recovery-lean46.zip}. Its SHA-256 digest is
\begin{center}
{\small\ttfamily d23d0ab67bc7cfc9b91e99efffdbed5b0e15ac75d69ddd6b9d82e58b476b5541}
\end{center}

\appendix
\parthead{The five-letter certificate}{All 80 queries and both checks}{fiveexample}
The table uses the one-based letters from page 1. Each line contains
two queries. The two weights in each half are $547r_i=(u_i,v_i)$
from page~\pageref{worked}. To check this certificate, form the 200
test columns ($10$ position pairs and $20$ ordered image pairs).
The first 78 rows have rank 78 by exact elimination. For each column,
sum $u_i$ and $v_i$ over its ones. Both sums are zero. Finally
$u_iv_j-u_jv_i\ne0$ for each of the 3,160 pairs $i<j$. The two
terminal rows fix the normalization. These checks suffice by
page~\pageref{decode}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.01}
\begin{tabular}{@{}rcrr@{\hspace{32pt}}rcrr@{}}
\toprule
$i$ & Word & $u_i$ & $v_i$ & $i$ & Word & $u_i$ & $v_i$\\
\midrule
1 & 15432 & $425$ & $565$ & 41 & 15234 & $-34$ & $-811$\\
2 & 25314 & $638$ & $-130$ & 42 & 51423 & $471$ & $343$\\
3 & 45132 & $265$ & $-66$ & 43 & 51243 & $25$ & $-739$\\
4 & 24531 & $-50$ & $-163$ & 44 & 12534 & $690$ & $-48$\\
5 & 15243 & $-182$ & $807$ & 45 & 51432 & $-50$ & $-710$\\
6 & 54231 & $531$ & $101$ & 46 & 25134 & $-656$ & $312$\\
7 & 15324 & $-319$ & $612$ & 47 & 52143 & $298$ & $-35$\\
8 & 23451 & $1217$ & $-332$ & 48 & 23514 & $-302$ & $197$\\
9 & 43215 & $1473$ & $-307$ & 49 & 21354 & $388$ & $-398$\\
10 & 53142 & $173$ & $378$ & 50 & 32154 & $17$ & $132$\\
11 & 35214 & $371$ & $17$ & 51 & 21543 & $-159$ & $149$\\
12 & 34215 & $-835$ & $177$ & 52 & 23154 & $-68$ & $19$\\
13 & 45123 & $862$ & $97$ & 53 & 42135 & $-315$ & $-97$\\
14 & 14325 & $520$ & $-274$ & 54 & 51342 & $-446$ & $559$\\
15 & 21345 & $141$ & $33$ & 55 & 15423 & $311$ & $-835$\\
16 & 24135 & $706$ & $-149$ & 56 & 13245 & $-580$ & $-31$\\
17 & 15342 & $-201$ & $-338$ & 57 & 53124 & $707$ & $-463$\\
18 & 42315 & $-578$ & $435$ & 58 & 53241 & $-556$ & $91$\\
19 & 32415 & $787$ & $-421$ & 59 & 13542 & $963$ & $-438$\\
20 & 54312 & $647$ & $-221$ & 60 & 31524 & $-388$ & $-149$\\
21 & 14523 & $-466$ & $275$ & 61 & 13425 & $-46$ & $222$\\
22 & 34521 & $1515$ & $-367$ & 62 & 53412 & $-324$ & $-6$\\
23 & 42513 & $114$ & $-241$ & 63 & 45213 & $-1009$ & $113$\\
24 & 54123 & $-1178$ & $120$ & 64 & 35421 & $-736$ & $270$\\
25 & 52413 & $384$ & $311$ & 65 & 14253 & $1133$ & $-212$\\
26 & 52341 & $506$ & $-254$ & 66 & 34125 & $-391$ & $246$\\
27 & 31452 & $-51$ & $151$ & 67 & 13254 & $-337$ & $247$\\
28 & 24513 & $511$ & $-183$ & 68 & 35241 & $854$ & $-126$\\
29 & 41253 & $33$ & $31$ & 69 & 43521 & $-661$ & $241$\\
30 & 52314 & $-707$ & $-84$ & 70 & 23415 & $-847$ & $116$\\
31 & 31245 & $439$ & $-2$ & 71 & 34512 & $-323$ & $227$\\
32 & 14532 & $-1187$ & $211$ & 72 & 25143 & $18$ & $-182$\\
33 & 45321 & $-118$ & $-144$ & 73 & 24351 & $-1167$ & $495$\\
34 & 12453 & $-796$ & $-35$ & 74 & 32541 & $-804$ & $289$\\
35 & 43152 & $-812$ & $66$ & 75 & 41325 & $-83$ & $-194$\\
36 & 35142 & $-489$ & $-161$ & 76 & 52431 & $-481$ & $62$\\
37 & 42351 & $779$ & $-97$ & 77 & 34152 & $863$ & $-217$\\
38 & 34251 & $-829$ & $-66$ & 78 & 21453 & $-370$ & $216$\\
39 & 41235 & $-497$ & $163$ & 79 & 41532 & $547$ & $0$\\
40 & 12435 & $106$ & $83$ & 80 & 51234 & $0$ & $547$\\
\bottomrule
\end{tabular}
\end{center}

\clearpage\markright{Checking the example}
\section{Reproducing the example from the table}\label{replay}
\lead{First check a single column.}
For $g_{1,2,3,5}$ the only ones occur in replies 11, 36, 64 and 68.
Their first weights sum to $371-489-736+854=0$ and their second
weights sum to $17-161+270-126=0$. The same calculation for each
of the other 199 columns proves that the checks vanish on
\emph{every} allowed score, by linearity.

\lead{Checking the rank.} Work with fractions. Visit the 200 columns
from left to right. If a column has a nonzero entry among rows that
have not yet supplied pivots, swap one such row to the next pivot
position, divide it by that entry and use it to clear that column in
the remaining rows. On the first 78 rows of Appendix~\ref{fiveexample}
this gives 78 pivots. The last two rows of the weight table,
$(547,0)$ and $(0,547)$, show that the two relations are independent.

\lead{Reproduce the missing answer on page~\pageref{worked}.}
Let $B$ contain those 78 rows. Solve $B^{\tr}x=v(35124)^{\tr}$ by
the same elimination. This system has 200 equations in 78 unknowns.
It is consistent because the rows span the evaluation space. Read off
the entries of $547x$ at the eight indices in the worked table.
All other entries of $x$ multiply zero replies in this example.
\lead{Checking the directions.} For each of the 80 weight pairs divide
both numbers by their greatest common divisor and make the first
nonzero number positive. No pair is zero, and all 80 reduced pairs
are distinct. For instance, reply 11 reduces to $(371,17)$, while
reply 36 reduces to $(489,161)$. This is an alternative to listing
all the two-by-two determinants.

\lead{A change that breaks the guarantee.} Replace only the last word
by $12345$, keeping the first 79. The first 78 rows still have
rank 78. But now omit replies 2 and 7 from the modified list.
Elimination on the remaining 78 rows gives rank 77. Thus the modified
list still identifies the function with exact answers, but it can
no longer correct every single error. This example explains why checking
the rank of the full panel alone would miss the main issue.

\end{document}